\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm,array,tabularx}
\hypersetup{
  pdftitle={Fibonacci and Bloom Compilers for Threshold Hardness Magnification},
  pdfauthor={Zachary A. Hampton and Bilal Khan}
}

\newcommand{\idunderscore}{\textunderscore\penalty0\hskip0pt\relax}
\DeclareRobustCommand{\id}[1]{\ifmmode\text{\ttfamily\let\_\idunderscore #1}\else{\ttfamily\let\_\idunderscore #1}\fi}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\Pr}
\newcommand{\Bit}{\mathbb{F}_2}
\newcommand{\THR}{\mathrm{THR}}
\newcommand{\MAJ}{\mathrm{MAJ}}
\newcommand{\PAR}{\mathrm{PARITY}}
\newcommand{\ORgate}{\mathrm{OR}}
\newcommand{\TC}{\mathsf{TC}^0}
\newcommand{\classE}{\mathsf{E}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\QP}{\mathsf{QP}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ttab}{\operatorname{tt}}
\newcommand{\nnz}{\operatorname{nnz}}

\begin{document}

\preprinttitle{Fibonacci and Bloom Compilers for\\
Threshold Hardness Magnification}
  {Zachary A. Hampton and Bilal Khan}
  {School of Computer Science and Engineering, California State University, San Bernardino\\
   \{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
Assume that one fixed clocked kernel language in deterministic $\mathsf{E}$ has nonuniform depth-$D_0$ literal unit-weight majority circuits with at most $Cn^j$ wires on $n$-bit queries, for constants $D_0,j,C$ independent of input length and compiler depth.
We study the sparse lookup language $Y_{r,m^5}$ on $N=2^m$ bits, where $m\ge 4096$, $r=\lfloor\sqrt m\rfloor$ and $B=2^r$.
Membership requires a successful table lookup and at most $2B$ differences from the truth table of a circuit with at most $m^5$ gates.
Both compilers recover a candidate circuit and encode the differences, avoiding the $B^j$ factor in the direct $O(N(Bm^2)^j)$ wire estimate.

For each fixed $d\ge 3$, the deterministic Fibonacci compiler decides membership exactly at depth $5D_0+d+2$ with $O(dNmB^{1/(2F_{d-2})}+Nm^{6j})$ wires, where $F_i$ are the Fibonacci numbers.
The randomized Bloom compiler uses depth $5D_0+4$ and $O(Nm^{6j})$ wires.
It has zero false positives for every seed and false-negative probability $<N^{-34}$ for each fixed member.
These bounds give sufficient conditions for $\mathsf{E}\not\subseteq\mathsf{TC}^0$ in terms of lower bounds at all constant depths.

Unconditionally, depth-three real-weight threshold circuits computing parity on inputs of weight at most $k$ need at least $Nk^{1/23}/50$ wires for $k\ge 1$ and $N\ge 2^{18}k^{5/3}$.
Our self-contained formal proof at depth two supplies a lemma for this argument. ScaleShift and the edge-slicing theorem of Wang and Zhang already give $\Omega(Nk/\log k)$ bottom wires at depth two for $2\le k\le N$.
Lean 4 verifies the two conditional circuit constructions, their wire and error bounds, and our shallow sparse-parity proofs.
The paper derives the simulation from $\mathsf{E}\subseteq\mathsf{TC}^0$ and proves the asymptotic implications in prose. We prove no unconditional separation.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Can a wire lower bound just above linear for one sparse language imply that
some deterministic exponential-time language has no polynomial-size,
constant-depth majority circuits?  We study this question for
$\classE=\mathsf{DTIME}[2^{O(n)}]$ and nonuniform $\TC$.
Hardness magnification seeks such implications by turning a hypothetical
circuit simulation into an unusually small circuit for a specific
problem~\citep{OS18,CJW19,MMW19,CHOPRS20,OPS21,CLY22,AM25}.
Our target is $\classE\not\subseteq\TC$.

\paragraph{The lookup problem.}
Write $N=2^m$, $r=\lfloor\sqrt m\rfloor$, and $B=2^r$.
Split the first half of the input into $r$ groups.  Their parities form an
address into a $B$-bit table in the second half.  The language $Y_{r,m^5}$
accepts exactly when the addressed bit is one and the entire input lies
within Hamming distance $2B$ of the truth table of some $m$-input circuit
with at most $m^5$ binary gates.  We call that truth table a center.
The language belongs to $\NP\cap\QP\cap\classE$ and has
$\log_2|Y_{r,m^5}|=\Theta(Bm)$ at each length under consideration
(Section~\ref{sec:prelim-defs}).

\paragraph{Where the wire cost arises.}
Fix one clocked language $L_{\mathrm{kern}}\in\classE$ whose tags specify
the queries in Table~\ref{tab:tags}.  If $\classE\subseteq\TC$, this
language has depth-$D_0$ majority circuits with at most $Cn^j$ wires on
$n$-bit queries for some constants $D_0,j,C$.  The exponent $j$ is unknown.
For example, charging this simulation bound for a query of length
$O(Bm^2)$ at each coordinate gives $O(N(Bm^2)^j)$ wires.
This estimate alone cannot contradict a depth-$t$ lower bound of
$\Omega(NB^{c_t}/\poly(m))$ when $j>c_t$.

\paragraph{How the compilers share work.}
For each member, both constructions first recover a circuit whose truth
table differs from the input in at most $102B$ places. The $N$ coordinate queries now evaluate
a short circuit description, so each has length $O(m^6)$.  Only the shared
recovery and decision queries need longer inputs.  The deterministic
compiler encodes the differences by parity checks.  The randomized compiler
uses OR tests and accepts only when their outcomes certify the entire set
of differences.  The certificate prevents false positives even for a seed
that fails to isolate some coordinates.

\paragraph{What remains open.}
The two compilers turn suitable lower bounds at all constant depths into
a separation of $\classE$ from $\TC$.  We prove unconditional bounds only
at shallow depths.  Fixing all but one address group embeds sparse parity
into the lookup problem.  On this promise we prove a depth-three lower
bound for arbitrary real weights and give a self-contained depth-two proof
used in its derivation.  Section~\ref{sec:related} compares the latter with
the stronger bound from edge slicing.

\subsection{Models, Conventions, and Main Results}
\label{sec:results}

\paragraph{Circuit, wire, and oracle conventions.}
For the compilers, let $N=2^m$ with $m\ge m_0:=4096$, $r=\lfloor\sqrt m\rfloor\ge 64$, $B=2^r$, $S=m^5$, $L_0=\lceil 16m^5\log_2 m\rceil$, and $k=102B$.
Write $X_k(N)=\{z\in\{0,1\}^N : \wt(z)\le k\}$ for the Hamming ball of radius $k$, and $P_{n,k}$ for the promise problem of computing $\PAR_n(y)=\bigoplus_{i=1}^n y_i$ on inputs promised to satisfy $y\in X_k(n)$.
Write $F_0=0, F_1=1, F_n=F_{n-1}+F_{n-2}$ for the Fibonacci numbers and $\varphi=(1+\sqrt 5)/2\approx 1.618034$.
Let $W_t(Y)$ denote the minimum wire count of a literal majority circuit
of depth at most $t$ deciding $Y$ at the length in question.
For other circuit classes we put the class in the subscript.

Throughout all compiler upper bounds (Sections~\ref{sec:prelim}--\ref{sec:bloom}), circuits are layered directed acyclic graphs of \emph{literal unit-weight majority} ($\MAJ$) gates allowing signed literal inputs ($x_i,\bar x_i$), Boolean constants ($0,1$), wire repetition, and unrestricted fan-out, where \emph{every physical incoming pin}---including raw literals, gate outputs, repeated carries, constant padding wires, and adjacent-layer relays---is charged in the wire count.
Concretely, for an unsigned sum of $M$ literals and an integer threshold $\theta\in[1,M]$, the odd-majority realization $[\sum_{i=1}^M y_i\ge\theta]$ uses $M-\theta$ constant~$1$ pins and $\theta-1$ constant~$0$ pins ($2M-1$ pins total), while the strict even-majority realization uses $M-\theta+1$ constant~$1$ pins and $\theta-1$ constant~$0$ pins ($2M$ pins total, requiring at least $M+1$ votes).
When a gate output is hardwired to a constant, every downstream constant pin use is still charged.
For the lower bounds in Section~\ref{sec:lowerbounds}, we work with the class of \emph{arbitrary real-weight linear threshold} ($\THR$) gates $\ind[\sum_{i\in S} w_i x_i\ge\theta]$ ($w_i,\theta\in\R$) with arbitrary skip wires across layers, charging one wire per nonzero edge. A real threshold gate simulates a literal majority gate with at most as many nonzero edges as charged pins.

Before choosing any simulation constants, we fix \emph{one} deterministic clocked tagged kernel language $L_{\mathrm{kern}}\in\classE=\mathsf{DTIME}[2^{O(n)}]$ handling all required tag roles (Table~\ref{tab:tags}, with explicit format selectors for unfused/balanced widths and Hall-free/Hall-table modes).
Under $\classE\subseteq\TC$, this fixed language $L_{\mathrm{kern}}$ admits nonuniform depth-$D_0$ literal unit-weight $\MAJ$ circuits with at most $Cn^j$ wires on every query length $n\ge 1$.
The positive integers $D_0,j,C$ are fixed independently of $m$ and $d$.
Shared relays normalize the circuits to adjacent layers at a constant factor absorbed into $C$.
We write $L_{\mathrm{kern}}\in\TC_{D_0}[n^j]$ for this simulation hypothesis.
Whenever a new generic sketch verifier is added (Theorem~\ref{thm:proj-winwin}(b)), we fix the concrete sketch family and its padded tagged language \emph{before} invoking $\classE\subseteq\TC$ to obtain its simulation constants $(D_0,j)$.
All tagged inputs use self-delimiting framing, length guards before parameter expansion, explicit irreducible field presentations on the input, and a uniform timeout $2^{cn}$ in the received input length $n$; nonuniform advice is fixed outside the machines.
Finitely many small lengths ($m<m_0=4096$) are hardwired into the nonuniform family.

\paragraph{Deterministic compilers (Section~\ref{sec:det-compilers}).}
The first compiler removes $j$ from the exponent of $B$ by using two-stage circuit recovery ($N\to N/s\to 100B$) followed by sparse LDPC parity hashing on the light residual $z_2=x\oplus\ttab(C_2)$ ($\wt(z_2)\le 102B$).

\begin{theorem}[Three-stage base-$K$ compiler]
\label{thm:base-k-compiler}
Fix the single clocked tagged language $L_{\mathrm{kern}}\in\classE$ of Table~\ref{tab:tags}, and assume $L_{\mathrm{kern}}\in\TC_{D_0}[n^j]$ for constants $D_0,j\ge 1$.
Then for every fixed integer $d\ge 1$ and all dyadic $N=2^m$ ($m\ge 4096$), exact membership in $Y_{r,m^5}$ ($r=\lfloor\sqrt m\rfloor$, $B=2^r$) is computed by a literal unit-weight $\MAJ$ circuit of wire count
\[
  W_{\mathrm{out}} \;=\; O\!\left(d\cdot N m\cdot B^{1/d} \;+\; N\cdot m^{6j}\right)
\]
and scheduled depth $5D_0+d+18$ using a $(102B)$-wise Hall lookup table, depth $5D_0+d+15$ without Hall tables (depth $5D_0+d+14$ with flags absorbed into Tag~3), and depth $5D_0+d+3$ using balanced-prefix readout substitution.
Consequently, any worst-case lower bound $W_t(Y_{r,m^5})=\Omega(NB^{c_t}/\poly(m))$ at depth $t=5D_0+d+3$ with $d\cdot c_t>1$ refutes $L_{\mathrm{kern}}\in\TC_{D_0}[n^j]$ for that fixed $(D_0,j)$; in particular, any all-depth lower-bound sequence satisfying $\limsup_{t\to\infty} t\cdot c_t>1$ gives a contradiction for every candidate pair $(D_0,j)$ and therefore implies $\classE\not\subseteq\TC$.
Moreover, replacing Stage~3A's even-base-$K$ circuit by $K_3=52000Bm$ internal $\PAR$ gates (fan-in $\le N/(512B)$) yields depth $5D_0+15$ ($5D_0+4$ fused), $O(Nm^{6j})$ majority wires, and at most $102Nm$ internal parity wires.
\end{theorem}

Replacing Stage~3A's $d$-digit base-$K$ decomposition with a zero-preserving Fibonacci parity cascade topped by a three-layer even-base-$\sqrt k$ finish gives a $B$-exponent of $1/(2F_{d-2})=\Theta(\varphi^{-d})$.

\begin{theorem}[Deterministic Fibonacci compiler at Hall-free depth $5D_0+d+2$]
\label{thm:fib-compiler}
Fix $L_{\mathrm{kern}}\in\classE$ (Table~\ref{tab:tags}) and assume $L_{\mathrm{kern}}\in\TC_{D_0}[n^j]$.
For every fixed integer $d\ge 3$ and every $N=2^m$ with $m\ge4096$,
a literal unit-weight $\MAJ$ circuit decides $Y_{r,m^5}$ exactly with
\begin{equation}
  d_{\mathrm{out}} \;\le\; t \;=\; 5D_0 + d + 2,
  \qquad
  W_{\mathrm{out}} \;=\; O\!\left(d\cdot N m\cdot B^{\frac{1}{2 F_{d-2}}} \;+\; N\cdot m^{6j}\right)
  \label{eq:fib-headline}
\end{equation}
after padding to depth $t$ with identity relays if necessary.
Table~\ref{tab:depths} gives the depths of the other variants.
At fixed $D_0$, as $d\to\infty$, Binet's formula gives $\frac{1}{2F_{d-2}}=\frac{\sqrt 5}{2}\varphi^{5D_0+4}\varphi^{-t}(1+o(1))$.
Hence any worst-case lower bound $W_t(Y_{r,m^5})=\Omega(NB^{c_t}/\poly(m))$ at a single depth $t=5D_0+d+2$ with $2F_{d-2}c_t>1$ refutes $L_{\mathrm{kern}}\in\TC_{D_0}[n^j]$ for that fixed $(D_0,j)$, while any all-depth lower-bound sequence satisfying $\limsup_{t\to\infty}\varphi^t c_t=\infty$ yields a contradiction at some depth $t=5D_0+d+2$ for every candidate $(D_0,j)$ and therefore implies $\classE\not\subseteq\TC$.
\end{theorem}

The next theorem gives two alternative deterministic sketches for Stage~3A. The wire bounds concern the sketches themselves.

\begin{theorem}[Hardware expander peeling and block-compressed Fibonacci]
\label{thm:peeling-and-blockfib}
Let $m\ge 4096$ and $k=102B$.
\begin{enumerate}
  \item[(a)] \emph{(Pure non-parity hardware peeling and one-round adversary ceiling.)} For every fixed integer $q\ge 1$ ($d=2q-1$), there is a deterministic depth-$d$ literal unit-weight $\MAJ^d$ injective sketch $f_{\mathrm{peel}}:X_k(N)\hookrightarrow\{0,1\}^M$ with fixed good advice of length $\poly(B,m)$ (efficiently evaluable given that advice, $M=\poly(B,m)$, zero parity gates, and zero alternating sums) using $O_q(Nm^{3/2}k^{1/q})=O_d(Nm^{3/2}k^{2/(d+1)})$ wires.
  Conversely, for \emph{every} bipartite graph of left degree at most $D$ with no private buckets and $k\le N$, there exists $S\subseteq[N]$ of size $|S|\le k$ whose one-round unpeeled singleton remainder $S_{\mathrm{rem}}=\{i\in S : \forall u\in\Gamma(i),\,\deg_S(u)\ge 2\}$ satisfies $|S_{\mathrm{rem}}|\ge\lfloor k/(D+1)\rfloor$; the same one-round bound extends to ordered (prefix-$\ORgate$) bucket peeling provided that at least $\lfloor k/(D+1)\rfloor$ distinct sites are never first in any incident bucket (without asserting automatic multi-round nesting).
  \item[(b)] \emph{(Block-compressed Fibonacci + $\ORgate$-disjunct.)} For every fixed integer $d\ge 3$ and all $m\ge 4096$ (using the block-compressed construction for $m\ge m_0(d)$ and identity-with-relays on the finite remainder $m<m_0(d)$), there is a deterministic depth-$d$ literal unit-weight $\MAJ^d$ injective sketch $f_{\mathrm{blk}}:X_k(N)\hookrightarrow\{0,1\}^M$ with fixed good advice of length $\poly(B,m)$ (efficiently evaluable given that advice, $M=O_d(k^2m^{2d-2})$) using $O_d(Nm^{2d-3}k^{1/F_d})$ wires.
  For $d\ge 4$ the exponent $1/F_d$ is smaller than $1/(2F_{d-2})$. The two sketches have different polynomial factors in $m$ and different readout requirements.
\end{enumerate}
\end{theorem}

\paragraph{Randomized compiler (Section~\ref{sec:bloom}).}
A certified Bloom filter removes the factor depending on $B$ from the wire bound. Its error guarantee applies to each fixed input.

\begin{theorem}[One-sided randomized Bloom compiler at depth $5D_0+4$]
\label{thm:bloom-compiler}
Fix $L_{\mathrm{kern}}\in\classE$ (Table~\ref{tab:tags}) and assume $L_{\mathrm{kern}}\in\TC_{D_0}[n^j]$.
For every $m\ge 4096$, there is a probability distribution over literal unit-weight $\MAJ$ circuits $\{C_s\}$ on $\{0,1\}^N$ (indexed by a uniform $20000Bm^2$-bit seed $s$) such that:
\begin{enumerate}
  \item[(a)] With the balanced prefix and a certified decision tag, each
  $C_s$ has depth $5D_0+4$ and $O(Nm^{6j})$ literal unit-weight $\MAJ$
  wires. The construction uses no parity gates.
  \item[(b)] \emph{(Zero false positives.)} For every $x\notin Y_{r,m^5}$ and \emph{every} seed $s$, $C_s(x)=0$.
  \item[(c)] \emph{(False negatives.)} For every fixed $x\in Y_{r,m^5}$, $\Prb_s[C_s(x)=0]<N^{-34}$.
\end{enumerate}
For each length and each input distribution $\mu_N$ fixed independently
of the seed, averaging gives a deterministic $C_{s^*}$ with the same
depth and wire bounds and error at most $N^{-34}$ under $\mu_N$.
The seed may depend on $\mu_N$. A distributional lower bound ruling out
all such circuits for arbitrarily large $m$ refutes the fixed simulation.
If this holds for every constant depth $t$ and every wire budget $O(Nm^c)$
with constant $c$, then $\classE\not\subseteq\TC$.
\end{theorem}

\paragraph{Projection and shallow lower bounds (Section~\ref{sec:lowerbounds}).}
The sparse-parity lower bounds allow arbitrary input lengths $N$ and
radii $k$ in the stated ranges. The sketch compiler uses $k=102B$.

\begin{theorem}[Parity projection and compilation from an injective sketch]
\label{thm:proj-winwin}
For every $m\ge 4096$ ($n_0=\lfloor N/(2r)\rfloor$):
\begin{enumerate}
  \item[(a)] Setting constants outside the first group $G_0$ (with $x[N/2+2^{r-1}]=1$ and all other coordinates outside $G_0$ set to $0$) embeds $P_{n_0,2B-1}$ exactly into $Y_{r,m^5}$ at the fixed zero center $C\equiv 0$.
  Hence $W_{\mathcal{C}}(Y_{r,m^5})\ge W_{\mathcal{C}}(P_{n_0,2B-1})$ for every circuit class $\mathcal{C}$ closed under fixing input constants without wire increase (wire-monotone constant substitution).
  \item[(b)] Fix a deterministic depth-$d$, $W(N,k,d)$-wire $\MAJ^d$ injective sketch family $f:X_k(N)\hookrightarrow\{0,1\}^M$ with fixed good advice ($M,|\mathrm{seed}(f)|=\poly(B,m)$, $2^{O(Bm)}$-time evaluable on $X_k(N)$ given that advice).
  Include its verifier tags (\id{3\_gen} and $L_{\mathrm{par}}$, with program selector and adequate polynomial padding $q_3,q=\poly(B,m)\ge Bm$) in the fixed clocked language $L_{\mathrm{kern}}^{(f)}\in\classE$, and assume $L_{\mathrm{kern}}^{(f)}\in\TC_{D_0}[n^j]$ (which follows for some $(D_0,j)$ under $\classE\subseteq\TC$).
  Then $Y_{r,m^5}$ compiles to depth $\le 5D_0+d+3$ ($5D_0+d+14$ unfused) and $W(N,k,d)+O(Nm^{6j})$ wires, and $P_{N,k}$ simultaneously compiles to depth $\le D_0+d$ and $W(N,k,d)+N^{o(1)}$ wires.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional depth-1, depth-2, and depth-3 real $\THR$ wire lower bounds]
\label{thm:depth123-lbs}
\leavevmode
\begin{enumerate}
  \item[(a)] \emph{(Depth-one sketches.)} Let $H_1:\{0,1\}^N\to\{0,1\}^{G_1}$ have $W_1$ nonzero wires and separate $z$ from $z+e_i$ for all $z\in X_{k-1}(N)$, $i\notin\supp(z)$.
  \begin{itemize}
    \item If $H_1$ consists of $\ORgate$ gates ($k\ge 1$), then $W_1\ge kN-(k-1)G_1$. Separately, if an $\ORgate$ layer $H_1$ is injective on $Y_{r,m^5}$ itself ($m\ge 4096$), then $W_1\ge (2B-2)(N-B)-(2B-3)G_1$.
    \item If $H_1$ consists of unit-weight signed $\MAJ^1$ gates ($k\ge 2$) whose \emph{aggregate} input coefficients after combining repeated wires lie in $\{-1,0,1\}$, then $W_1\ge (N-(2k-1)G_1)\sqrt k$.
    \item If $H_1$ consists of arbitrary real-weight $\THR^1$ gates ($k\ge 5$, arbitrary $G_1\ge 1$), then
    \begin{equation}
      W_1 \;\ge\; \min\!\left(\frac{N^2}{64 G_1},\; \frac{1}{2} N \left(\frac{k-1}{4}\right)^{1/3}\right),
      \label{eq:thr1-hyperbolic}
    \end{equation}
    and via the strict intermediate bound $|L|>N/2$ in the proof, $W_1=DN$ with $D<\frac{1}{2}((k-1)/4)^{1/3}$ strictly forces $G_1>N/(64D)$.
  \end{itemize}
  \item[(b)] \emph{(Self-contained depth-two proof.)} Every $\THR^2$ circuit
  computing $\PAR_n$ or its complement for $n\ge 1$ satisfies
  $\max(W_1,n)\ge n^{3/2}/91$, where $W_1$ counts bottom-layer wires.
  For $n\ge 2$ the total wire count is at least $n^{3/2}/91$.
  Summing over disjoint $k$-blocks gives, for $2\le k\le N$,
  \[
    W_{\THR^2}(P_{N,k}) \;\ge\; \left\lfloor\frac{N}{k}\right\rfloor \frac{k^{3/2}}{91} \;=\; \Omega(N k^{1/2}).
  \]
  By Theorem~\ref{thm:proj-winwin}(a), $W_{\THR^2}(Y_{r,m^5})=\Omega((N/r)B^{1/2})$ for $m\ge 4096$, even at the zero center $C\equiv 0$.
  \item[(c)] \emph{(Depth-three sparse parity.)} For every $k\ge 1$ and $N\ge 2^{18}k^{5/3}$, every real-weight $\THR^3$ circuit with arbitrary skip wires computing $P_{N,k}$ satisfies
  \begin{equation}
    W_{\THR^3}(P_{N,k}) \;\ge\; \frac{1}{50} N k^{1/23}.
    \label{eq:thr3-lb}
  \end{equation}
  By Theorem~\ref{thm:proj-winwin}(a), every $\THR^3$ circuit computing $Y_{r,m^5}$ (for $m\ge 4096$, even restricted to the single zero center $C\equiv 0$) satisfies $W_{\THR^3}(Y_{r,m^5})\ge\frac{1}{50}\lfloor N/(2r)\rfloor(2B-1)^{1/23}=\Omega((N/r)B^{1/23})$.
\end{enumerate}
\end{theorem}

\paragraph{Scope.}
The lower bounds in Theorem~\ref{thm:depth123-lbs} stop at depth three.
Even for $D_0=1$, the Bloom compiler has depth nine and the Fibonacci
compiler has depth at least ten. These results therefore leave the target
separation open. Section~\ref{sec:lean} details the Lean proofs and their
hypotheses. The disclosure at the end describes the use of AI assistance.

\subsection{Comparison with prior work}
\label{sec:related}

\paragraph{Threshold circuits.}
For ordinary parity, the wire bounds of \citet{IPS97} and the subsequent
ScaleShift analysis of \citet{ZL26} concern the full Boolean cube.
For Andreev's function, \citet{KW16} prove a depth-two wire lower bound
of $\Omega(N^{5/2}/\log^{7/2}N)$ for linear threshold circuits with
constant advantage over random guessing on uniform inputs. Their depth-three result concerns a different function built
from small-biased sets and a majority vote of depth-two threshold circuits.
The majority output restriction matters when comparing with arbitrary real-weight $\THR^3$ circuits.

\paragraph{Sparse parity at depth two.}
A stronger asymptotic estimate than Theorem~\ref{thm:depth123-lbs}(b)
follows directly from existing results. Let $S(u)$ be the minimum number
of affine hyperplanes strictly slicing every edge of the $u$-cube.
For $3\le k\le N$, fix an input coordinate $i$, retain any $k$ coordinates
including $i$, and set all other inputs to zero. The restricted circuit
computes ordinary parity on the full $k$-cube.
The skip-wire elimination lemma of \citet{PS94}, in the form of
ScaleShift~\citep[Lemma~C.1]{ZL26}, forces at least $S(k-1)/2$ bottom
gates to read $i$, even with direct wires to the output. Restriction can
only remove these input wires. Summing over the $N$ distinct source
coordinates and applying \citet[Theorem~1.1]{WZ26} gives
\[
  W_1(P_{N,k}) \;\ge\; \frac{N}{2}S(k-1)
  \;\ge\; \frac{N(k-1)}{2(20\lfloor\log_3(k-1)\rfloor+8)}
  \;=\; \Omega\!\left(\frac{Nk}{\log k}\right).
\]
For $k=2$, every input must still feed a bottom gate. Otherwise its only
effect on the output would be monotone in a fixed direction, impossible
for parity on a two-coordinate restriction.
Theorem~\ref{thm:depth123-lbs}(b) provides a self-contained formal proof
with explicit constants. We use its dense-parity lemma in the depth-three
argument and claim no improvement at depth two.

\section{Preliminaries, Cutoff Verification, and the Shared Prefix}
\label{sec:prelim}

\subsection{The Sparse Language \texorpdfstring{$Y_{r,S}$}{Y\_\{r,S\}}, Cutoff \texorpdfstring{$m_0=4096$}{m\_0=4096}, and Parity Trees}
\label{sec:prelim-defs}

For a dyadic length $N=2^m$, index coordinates by $0,1,\dots,N-1$ in binary order, set $r=\lfloor\sqrt m\rfloor$, $B=2^r$, and $S=m^5$.
Partition the first half $[0,N/2)$ into $r$ contiguous groups $G_u=[\lfloor uN/(2r)\rfloor,\lfloor(u+1)N/(2r)\rfloor)$ ($0\le u<r$), define the $r$-bit address $a(x)=(\PAR(x|_{G_0}),\dots,\PAR(x|_{G_{r-1}}))$ MSB-first, and read the $B$-bit data table $z=x|_{[N/2,N/2+B)}$.
Let $\mathcal{C}_S$ denote the set of $m$-input binary circuits using constants, the $16$ binary Boolean operations, and at most $S$ gates.
Then $Y_{r,S}$ accepts $x\in\{0,1\}^N$ iff
\begin{equation}
  z[a(x)] = 1 \qquad\text{and}\qquad \exists C\in\mathcal{C}_S\text{ such that }\dist(x,\ttab(C)) \le 2B,
  \label{eq:Y-def}
\end{equation}
where $\dist$ is Hamming distance over the \emph{entire} $N$-bit word (including the data block).
Non-dyadic lengths and $m<m_0=4096$ are rejected (or hardwired).

\paragraph{Canonical encoding and cutoff $m_0=4096$.}
Put $L_0:=\lceil 16 m^5\log_2 m\rceil$.
With wire-index width $w=\lceil\log_2(m+S+2)\rceil\le 5\log_2 m+2$, each gate record takes $4+2w$ bits; a gate count, $S$ topologically ordered records, and a $w$-bit root pointer (with designated constants and canonical padding) fit inside $L_0$ bits, giving at most $2^{L_0}$ syntactically valid circuit codes (multiple codes may realize the same truth table).
Testing membership in $Y_{r,m^5}$ takes polynomial time given a witness $C\in\mathcal{C}_{m^5}$ (so $Y_{r,m^5}\in\NP$) and $2^{O(L_0+m)}=2^{O(m^5\log m)}$ deterministic time by enumerating $\mathcal{C}_{m^5}$ (so $Y_{r,m^5}\in\QP\cap\classE$).
Moreover, ranking all edit subsets of size at most $2B$ inside $\sum_{t=0}^{2B}\binom{N}{t}\le N^{2B}=2^{2Bm}$ yields $|Y_{r,m^5}|\le 2^{L_0+2Bm}\le 2^{3Bm}$ for $m\ge m_0$, while fixing $C\equiv 0$, $z[0]=1$, and $B$ edits in $[3N/4,N)$ gives $\log_2|Y_{r,m^5}|=\Theta(Bm)$.

\begin{lemma}[Eventual parameter inequalities at $m_0=4096$]
\label{lem:m0-cutoff}
For every integer $m\ge m_0=4096$ (so $r=\lfloor\sqrt m\rfloor\ge 64$), all of the following hold simultaneously:
\begin{enumerate}
  \item[(a)] $L_0\le m^6 < Bm$, $m^5 < B$, and $31.68\,B > 2 L_0\ln 2 + 10$;
  \item[(b)] $512 B < N$, $204\cdot 205 B \le N$, $2000 B < 24\cdot 2^{\lfloor m/2\rfloor}$, and $2^{78} B^{10} N^{-4} < 2^{-15000}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Observe first why $m_0=3969$ ($r=63$) fails for the third inequality of~(a): $B=2^{63}$ stays constant across $3969\le m\le 4095$ while $L_0$ grows, so $31.68\,B/(2L_0\ln 2+10)$ drops below $1$ throughout $4057\le m\le 4095$ (reaching $0.9534$ at $m=4095$) before jumping to $1.904$ at $m=4096$.
For $r\ge 64$, we have $m<(r+1)^2$.
Since $65^{10} < 2^{65}$ and $(66/65)^{10}<2$, induction on $r\ge 64$ gives $(r+1)^{10}<2^{r+1}$, whence $\log_2 m < 2\log_2(r+1) < (r+1)/5$ and
\[
  L_0 \;=\; \lceil 16 m^5\log_2 m\rceil \;\le\; \frac{16}{5}(r+1)^{11} + 1.
\]
At $r=64$, $31.68\cdot 2^{64} > 5.84\times 10^{20}$, whereas $1.4\big(\frac{16}{5}\cdot 65^{11}+1\big)+10 < 3.93\times 10^{20}$; since $(66/65)^{12}<2$ and $2\ln 2<1.4$, the inequality $31.68\cdot 2^r > 2L_0\ln 2+10$ propagates for all $r\ge 64$.
Similarly, $m^5<(r+1)^{10}<2^r\cdot 2$ (and in fact $65^{10}<2^{61}<2^{64}$, giving $m^5<B$ for all $r\ge 64$), and $16\log_2 m+1<m$ gives $L_0\le m^6<Bm$.
For the first three bounds in~(b), use $\lfloor m/2\rfloor-r\ge 1984$.
For the last one, $78+10r-4m\le 78+10r-4r^2\le -15666$ for $r\ge64$.
\end{proof}

\begin{lemma}[Depth-4 unit-weight majority parity trees]
\label{lem:depth4-parity}
For any power-of-two width $w=2^h\ge 2$, exact $\PAR_w$ is computed by a strictly layered depth-$4$ literal unit-weight $\MAJ$ circuit of fewer than $7 w^{3/2}$ physical pins.
\end{lemma}
\begin{proof}
In depth~$2$, $n$ odd-majority step gates $[\sum_{i=1}^n x_i\ge t]$ ($1\le t\le n$, each $2n-1$ pins) followed by the alternating readout $[\sum_{t=1}^n (-1)^{t+1} q_t\ge 1]$ ($2n-1$ pins) use $P(n)=(n+1)(2n-1)\le\frac{9}{4}n^2$ pins (checked for all $n\ge 1$: $\frac{9}{4}n^2-(2n^2+n-1)=\frac{1}{4}(n-2)^2\ge 0$).
Split $w=2^h$ dyadically into $w_b=w/w_a$ blocks of size $w_a=2^{\lfloor h/2\rfloor}$, so $w_a\le\sqrt w$ and $w_b\le\sqrt{2w}$.
Computing depth-$2$ parities of all $w_b$ blocks and a depth-$2$ parity of the $w_b$ block parities costs
\[
  w_b P(w_a) + P(w_b) \;\le\; \frac{9}{4}\big(w w_a + w_b^2\big) \;\le\; \frac{9}{4}\big(w^{3/2} + 2w\big) \;<\; 7 w^{3/2}
\]
for every $w\ge 2$ (for $w=2$, $w_a=1, w_b=2$ gives $2(2)+9=13 < 7\cdot 2^{3/2}\approx 19.8$; for $w\ge 4$, $\frac{9}{4}(1+2/\sqrt w)\le\frac{9}{2}<7$).
Masked-out positions in an affine row are padded with constant~$0$ pins, charging the full width $w$ even for an empty mask.
\end{proof}

\paragraph{Short-mask parity separation over $\F_{2^m}$.}
Fix an irreducible degree-$m$ polynomial over $\Bit$ ($m+1$ bits) presenting $\F_{2^m}$, with a standard binary inner product $\langle\cdot,\cdot\rangle_{\Bit}$.
For a subset $I$ of size $s<N$ indexed by $0\le t<s$ and a uniformly random pair $(\gamma,\delta)\in\F_{2^m}^2$ (taking $0^0=1$), define the masked parity $\bigoplus_{t=0}^{s-1}\langle\delta,\gamma^t\rangle_{\Bit}\,x_{\pi(t)}$.
Whenever a nonzero difference vector $\Delta\in\{0,1\}^N$ hits $\pi([0,s))$ in at least one coordinate, the polynomial $Q_\Delta(X)=\sum_{t:\,\Delta_{\pi(t)}=1} X^t\in\F_{2^m}[X]$ is nonzero of degree $<s$, so it has at most $s-1$ roots in $\F_{2^m}$.
Whenever $Q_\Delta(\gamma)\ne 0$, the uniform inner product $\langle\delta,Q_\Delta(\gamma)\rangle_{\Bit}$ equals $1$ with probability exactly $1/2$.
Hence conditional on a hit, the masked parity detects $\Delta$ with probability at least $\frac{1}{2}(1-s/N)$ (at least $1/4$ whenever $s\le N/2$).

\subsection{Shared Two-Stage Circuit Recovery (Unfused Prefix)}
\label{sec:unfused-prefix}

All three compilers (Theorems~\ref{thm:base-k-compiler}, \ref{thm:fib-compiler}, and~\ref{thm:bloom-compiler}) share a deterministic two-stage circuit-recovery prefix that takes an arbitrary $x\in\{0,1\}^N$ and produces a candidate circuit code $C_2\in\mathcal{C}_{m^5}$, validity flags $(\mathrm{valid}_1,\mathrm{valid}_2)$, and residual $z_2=x\oplus\ttab(C_2)$ such that whenever $x\in Y_{r,m^5}$, both flags equal $1$ and $\wt(z_2)\le 102B$.
We first verify the unfused prefix (depth $4D_0+13$) before presenting the balanced-prefix fusion (depth $4D_0+3$) in Section~\ref{sec:balanced-prefix}.

\begin{proposition}[Two-stage circuit recovery, unfused prefix]
\label{prop:unfused-prefix}
Fix the clocked tagged language $L_{\mathrm{kern}}$ of Table~\ref{tab:tags} and assume $L_{\mathrm{kern}}\in\TC_{D_0}[n^j]$.
For every $m\ge 4096$, there exists fixed nonuniform advice defining a strictly layered literal unit-weight $\MAJ$ prefix of depth $4D_0+13$ and $O(Nm^{6j})$ wires outputting $(C_2,\mathrm{valid}_1,\mathrm{valid}_2,z_2)$ with $z_2=x\oplus\ttab(C_2)$ such that for every $x\in Y_{r,m^5}$ (and indeed every $x\in\{0,1\}^N$ within Hamming distance $2B$ of some $C\in\mathcal{C}_{m^5}$), $\mathrm{valid}_1=\mathrm{valid}_2=1$ and $\wt(z_2)\le 102B$.
\end{proposition}
\begin{proof}
We construct Stages~1A--2C in execution order, tracking every probabilistic bound, field presentation, clock length, and physical wire.

\emph{Stage~1A (coarse key $k_0\in\{0,1\}^{t_0}$, depth~$4$).}
Set $t_0=1000B$ and $s=2^{\lfloor m/2\rfloor}$ (so $U:=N/s\le\sqrt{2N}$).
Choose $t_0$ independent uniformly random affine permutations $\pi_\ell(t)=a_\ell t+b_\ell$ over $\F_{2^m}$ ($a_\ell\in\F_{2^m}^\times, b_\ell\in\F_{2^m}$) and independent short masks $(\gamma_\ell,\delta_\ell)\in\F_{2^m}^2$, computing the masked parity $k_{0,\ell}$ of $x$ on $\pi_\ell([0,s))$ via Lemma~\ref{lem:depth4-parity}.
\begin{itemize}
  \item \emph{Overlap bound:} For each fixed $p\in[N]$, $\Prb[p\in\pi_\ell([0,s))]=s/N\le N^{-1/2}$.
  Across $t_0=1000B$ independent rows,
  \begin{align*}
    \Prb[\exists p\in[N]\text{ sampled }\ge 10\text{ times}]
    &\;\le\; N\binom{1000B}{10} N^{-5}
     \;\le\; \frac{10^{30}}{10!} B^{10} N^{-4} \\
    &\;<\; 2^{78} B^{10} N^{-4} \;<\; 2^{-15000}
  \end{align*}
  by Lemma~\ref{lem:m0-cutoff}(b).
  When this event avoids failure, every $2B$-edit set corrupts at most $9\cdot 2B=18B$ bits of $k_0$, even when chosen adversarially after inspecting the bank.
  \item \emph{Pair separation:} Fix distinct codes $C,C'\in\mathcal{C}_{m^5}$ with $\Delta=\ttab(C)\oplus\ttab(C')$ of weight $w>U$.
  Since affine permutations over $\F_{2^m}$ are exactly $2$-transitive (solving $a_\ell t_1+b_\ell=p_1$ and $a_\ell t_2+b_\ell=p_2$ uniquely for $a_\ell\ne 0, b_\ell$), the hit count $X=|\pi_\ell([0,s))\cap\supp(\Delta)|$ has mean $\mu=ws/N>1$ and factorial moment $\E[X(X-1)]=\frac{w(w-1)s(s-1)}{N(N-1)}\le\mu^2$ (as $(w+s-1)N-ws=(w-1)(N-s)+s(N-1)\ge 0$).
  By Paley--Zygmund (Cauchy--Schwarz), $\Prb[X>0]\ge\mu/(1+\mu)>1/2$.
  Combined with the independent short mask (probability $\ge\frac{1}{2}(1-s/N)\ge 1/4$), each row separates $(C,C')$ with probability $\ge 1/8$, giving mean $\ge 125B$.
  By multiplicative Chernoff, the probability of at most $36B$ disagreements is at most $\exp(-(125-36)^2 B/250)=\exp(-31.684B)$.
  Summing over at most $2^{2L_0}$ pairs and \emph{adding} the overlap failure probability afterwards (preserving row independence during Chernoff) gives total failure probability $< 2^{2L_0} e^{-31.684B} + 2^{-15000} < 1$ by Lemma~\ref{lem:m0-cutoff}(a).
  \item \emph{Cost:} Depth~$4$; at most $t_0\cdot 7s^{3/2}=O(BN^{3/4})=o(N)$ pins; advice $4mt_0+m+1\le 4001Bm$ bits.
\end{itemize}

\emph{Stages~1B--1C (decode $C_1$ and form $z_0=x\oplus\ttab(C_1)$, depth $2D_0+2$).}
Fix a good Stage~1A bank.
Tag~1 receives $(\id{tag}=1, m, \id{mod\_m}, \id{bank\_0\_seed}, k_0, \id{bit\_idx})$ padded to $q_1=5000Bm$ bits (Table~\ref{tab:tags}), enumerates all $\le 2^{L_0}$ codes in $\mathcal{C}_{m^5}$ in deterministic order, and outputs the lexicographically first $C_1$ whose Stage~1A key lies within Hamming distance $18B$ of $k_0$ (with $\mathrm{valid}_1=1$; else a fixed legal dummy code and $\mathrm{valid}_1=0$).
Runtime is $2^{O(L_0+m)}\poly(B,m)\le 2^{O(q_1)}$ since $L_0\le m^6<Bm$ by Lemma~\ref{lem:m0-cutoff}(a).
Querying all $\le m^6+1$ output bits costs $O(m^6 q_1^j)=N^{o(1)}=o(N)$ wires at depth $D_0$.
If $x\in Y_{r,m^5}$ is witnessed by $C$, then $C$ qualifies within $18B$ of $k_0$, so $\mathrm{valid}_1=1$ and the keys of $C_1$ and $C$ differ in at most $36B$ positions, forcing $\dist(C_1,C)\le U$ and $\wt(z_0)\le U+2B$.
Stage~1C invokes $N$ parallel copies of Tag~4 on $(\id{tag}=4, m, C_1, i)$ (padded length $q_4=2m^6$, polynomial-time topological evaluation, depth $D_0$, $O(Nm^{6j})$ wires including broadcast of $C_1$) and computes $z_{0,i}=x_i\oplus C_1(i)$ in depth~$2$ ($9N$ odd-majority pins, or $6N$ strict even fan-in-$2$ pins; shared $x$-bus relays cost $O((D_0+1)N)$ pins).

\emph{Stage~2A (refinement key $k_2=(k_{2,1},\dots,k_{2,t_2})$, depth~$5$).}
Set $t_2=100L_0\le 100m^6$, $b=2^{\lceil\log_2(24\sqrt N)\rceil}\in[24\sqrt N,48\sqrt N)$, $R_2=1024B$, and $s_2=b/R_2$ (exact power of two, $s_2\le N/2$).
Supply a \emph{separate} irreducible polynomial \id{mod\_b} of degree $\log_2 b$ presenting $\F_b$ (since $\log_2 b$ need not divide $m$; e.g., at $m=4096$, $\log_2 b=2053\nmid 4096$).
In each independent round $\ell\in[t_2]$:
\begin{enumerate}
  \item Permute $[N]$ via a uniform affine permutation $\pi_\ell$ over $\F_{2^m}$ into $b$ equal buckets of size $N/b$, and take the bucket $\ORgate$ vector $w_\ell\in\{0,1\}^b$ (depth~$1$, $t_2(2N-b)=O(Nm^6)$ pins).
  \item Permute $[b]$ via an independent uniform affine permutation $\sigma_\ell$ over $\F_b$ into $R_2$ disjoint blocks of size $s_2$, and compute an independent short-mask parity over $\F_{2^m}$ on each block using Lemma~\ref{lem:depth4-parity} (depth~$4$, $\le t_2 R_2\cdot 7 s_2^{3/2}=O(m^6 N^{3/4} B^{-1/2})=o(N)$ pins).
\end{enumerate}
\emph{Simultaneous triple separation:} Fix any triple $(C_1,C,C')\in\mathcal{C}_{m^5}^3$ with $\dist(C,C_1),\dist(C',C_1)\le U$ and $\dist(C,C')>100B$.
Put $u_0=\ttab(C)\oplus\ttab(C_1)$ and $u'_0=\ttab(C')\oplus\ttab(C_1)$, so $|u_0\cup u'_0|\le 2U\le 2\sqrt{2N}<3\sqrt N$.
Select $A\subseteq u_0\triangle u'_0$ of size $100B$ in fixed order.
\begin{itemize}
  \item In $\pi_\ell$, any distinct pair collides with probability $(N/b-1)/(N-1)\le 1/b$, so each $i\in A$ collides with $(u_0\cup u'_0)\setminus\{i\}$ with probability $\le 3\sqrt N/b\le 1/8$.
  Expected contaminated elements in $A$ are $\le 12.5B$; by Markov, with probability $\ge 1/2$, at least $75B$ elements of $A$ are isolated, creating $\ge 75B$ distinct differing buckets $D_\ell$ between the bucket $\ORgate$ vectors of $u_0$ and $u'_0$.
  \item Fix $D'_\ell\subseteq D_\ell$ of size $75B$ \emph{before} exposing $\sigma_\ell$.
  In $\sigma_\ell$, expected ordered same-block pairs in $D'_\ell$ are at most $75B(75B-1)/R_2<5.625B$.
  By Markov, with probability $>2/3$ ($5.625/17<1/3$), fewer than $17B$ such pairs occur.
  Adding the $75B$ diagonal pairs gives $\sum_{a=1}^{R_2}|J_a\cap D'_\ell|^2<92B$, so Cauchy--Schwarz yields $M(\sigma_\ell)=\#\{a : J_a\cap D'_\ell\ne\varnothing\}>(75^2/92)B>61B$ hit blocks.
  \item Conditional on $(\pi_\ell,\sigma_\ell)$, each hit block contains a nonzero difference vector, so its independent short mask separates $u_0$ from $u'_0$ with probability $\ge 1/4$ (mean $\ge 15.25B$).
  By Chernoff, $\Prb[\le 4B\text{ disagreements}]\le\exp(-11.25^2 B/30.5)<e^{-4.14B}<1/6$.
\end{itemize}
Combining the three steps bounds per-round failure by $1-\frac{1}{2}\cdot\frac{2}{3}\cdot\frac{5}{6}=\frac{13}{18}<\frac{3}{4}$.
Across $t_2=100L_0$ independent rounds, $(3/4)^{100L_0}<2^{-41.5L_0}\ll 2^{-3L_0}$, so a union bound over all $\le 2^{3L_0}$ triples succeeds with probability $1-o(1)$.
Because the guarantee holds simultaneously over all triples, $C_1$ may depend arbitrarily on $x$.
Meanwhile, changing one coordinate of $z_0$ flips at most one bucket $\ORgate$ and hence (by block disjointness) at most one key bit per round; thus $2B$ edits change at most $2B$ bits of $k_{2,\ell}$ in every round $\ell$.

\emph{Stages~2B--2C (decode $C_2$ and form $z_2=x\oplus\ttab(C_2)$, depth $2D_0+2$).}
Tag~2 receives $(\id{tag}=2, \id{fmt}, m, \id{mod\_m}, \id{mod\_b}, C_1, \id{bank\_2\_seeds}, k_2, \id{bit\_idx})$ padded to $q_2=4Bm^8$ bits (where the short format selector $\id{fmt}$ distinguishes the unfused vs.\ balanced prefix widths of Proposition~\ref{prop:balanced-prefix}; storing $t_2(4m+2R_2 m+R_2)+m^6+O(m)$ bits, the tighter bound $L_0\le 16m^5\log_2 m+1$ rather than $L_0\le m^6$ gives leading term $200 L_0 R_2 m\approx 2.344 Bm^8$ at $m=4096$, keeping the total strictly below $4Bm^8$ for all $m\ge 4096$).
It enumerates all $C'\in\mathcal{C}_{m^5}$ with $\dist(C',C_1)\le U$, computes the Stage~2A key of $\ttab(C')\oplus\ttab(C_1)$, and returns the lexicographically first $C_2$ within distance $2B$ of $k_{2,\ell}$ in every round $\ell\in[t_2]$ (with $\mathrm{valid}_2=1$; else dummy code and $\mathrm{valid}_2=0$).
Runtime is $2^{O(L_0+m)}\poly(B,m)\le 2^{O(q_2)}$, and wires are $O(m^6 q_2^j)=o(N)$.
On any $x\in Y_{r,m^5}$ witnessed by $C$, $C$ qualifies, so $\mathrm{valid}_2=1$ and the triangle inequality puts $C_2$ within key distance $4B$ of $C$ in every round, forcing $\dist(C_2,C)\le 100B$ and hence $\wt(z_2)=\wt(x\oplus\ttab(C_2))\le 102B$.
Stage~2C forms $z_2=x\oplus\ttab(C_2)$ via $N$ copies of Tag~4 and depth-$2$ XOR in depth $D_0+2$ and $O(Nm^{6j})$ wires.
Summing layer counts gives $4+D_0+(D_0+2)+5+D_0+(D_0+2)=4D_0+13$.
\end{proof}

\newpage
\subsection{Balanced-Prefix Fusion and Readout Substitution (Depth \texorpdfstring{$4D_0+3$}{4D\_0+3})}
\label{sec:balanced-prefix}

We reduce the depth in Proposition~\ref{prop:unfused-prefix} by ten layers
while retaining the $O(Nm^{6j})$ wire bound. The proof balances the sample
and bucket widths and substitutes the parity readouts into the decoder
circuits.

\begin{lemma}[Alternating-sum readout substitution]
\label{lem:readout-sub}
Let $C_{\mathrm{dec}}$ be an adjacent-layered literal unit-weight $\MAJ$ circuit of depth $D_0$ and $W_{\mathrm{dec}}$ pins (having no zero-variable Layer-$1$ gates, after preserving any constant gates unchanged), some of whose input bits $a_1,\dots,a_T$ are each supplied as an alternating sum $a_\ell=\sum_{t=1}^{w_\ell}(-1)^{t+1} q_{\ell,t}\in\{0,1\}$ of monotone unary threshold steps $q_{\ell,1}\ge\dots\ge q_{\ell,w_\ell}\in\{0,1\}$ with $\max_\ell w_\ell\le w$.
Then substituting these alternating sums directly into the first gate layer of $C_{\mathrm{dec}}$ produces an equivalent depth-$D_0$ literal unit-weight $\MAJ$ circuit of at most $2\max(1,w)\,W_{\mathrm{dec}}$ pins, without increasing the query length or depth.
\end{lemma}
\begin{proof}
Because $C_{\mathrm{dec}}$ is normalized to adjacent layers, only Layer~$1$ reads input bits (including relays carrying inputs upward).
In any non-empty Layer-$1$ threshold gate $[\sum c_u y_u\ge\theta]$ of $f\ge 1$ signed pins, replace every positive occurrence of $a_\ell$ by $\sum_{t=1}^{w_\ell}(-1)^{t+1} q_{\ell,t}$ and every negative occurrence $\bar a_\ell=1-a_\ell$ by $1-\sum_{t=1}^{w_\ell}(-1)^{t+1} q_{\ell,t}$ (charging unchanged inputs with width $1$, and leaving any empty constant gate untouched rather than inflating $0$ pins to $1$).
Collect constants into the cutoff $\theta'$, rewrite negated summands $-q=(1-q)-1$, and repad with constant $0/1$ pins (hardwiring constant $0$ or $1$ if $\theta'$ falls outside the resulting variable range).
Each original pin expands to at most $\max(1,w)$ signed literals, so the expanded gate has at most $2\max(1,w)f$ physical pins (empty gates keep their zero cost).
Summing over Layer~$1$ (and leaving Layers $2,\dots,D_0$ unchanged) gives at most $2\max(1,w)\,W_{\mathrm{dec}}$ pins.
Note that whenever $q_{\ell,1}\ge\dots\ge q_{\ell,w_\ell}$, the substituted expression is guaranteed to lie in $\{0,1\}$ even on off-promise inputs.
\end{proof}

\begin{proposition}[Balanced-prefix fusion, depth $4D_0+3$]
\label{prop:balanced-prefix}
Fix $L_{\mathrm{kern}}$ (Table~\ref{tab:tags}) and assume $L_{\mathrm{kern}}\in\TC_{D_0}[n^j]$.
For every $m\ge 4096$, the two-stage circuit-recovery output $(C_2,\mathrm{valid}_1,\mathrm{valid}_2,z_2)$ of Proposition~\ref{prop:unfused-prefix} is computed by a strictly layered literal unit-weight $\MAJ$ prefix of exact depth $4D_0+3$ and $O(Nm^{6j})$ wires (selecting the balanced widths $(s,b,s_2)$ via the format selector $\id{fmt}$ in Tags~1 and~2).
\end{proposition}
\begin{proof}
Rebalance the sampling and bucket widths simultaneously as exact powers of two:
\[
  s \;=\; 2^{\lfloor(m-r)/2\rfloor}, \qquad
  U \;=\; \frac{N}{s}, \qquad
  b \;=\; 32 U, \qquad
  R_2 \;=\; 1024 B, \qquad
  s_2 \;=\; \frac{b}{R_2}.
\]
For $m\ge 4096$ ($r\ge 64$), we have $s\ge 2^{2016}\ge 32$, $s\le\sqrt{N/B}\le\sqrt N$, $NB\le U^2\le 2NB$, $R_2\mid b\le N$, and $s_2\le N/2$.
Because $s\le\sqrt N$, Stage~1A's overlap probability can only decrease; for $\dist(C,C')>U=N/s$, $\mu=ws/N>1$ is unchanged; and in Stage~2A, $|u_0\cup u'_0|\le 2U$ gives bucket collision probability $\le 2U/b=1/16\le 1/8$.
Hence all separation constants of Proposition~\ref{prop:unfused-prefix} remain valid (with a separate irreducible modulus of degree $\log_2 b$ for $\F_b$).

We now collapse the three expensive sub-stages:
\begin{enumerate}
  \item \emph{Stage~1A unary steps + Stage~1B (depth $1+D_0$):} Materialize only \emph{one} layer of unary threshold steps per Stage~1A row ($s$ step gates of $2s$ pins each).
  Since $s^2\le N/B$, all $1000B$ rows cost at most $2(1000B)s^2\le 2000N$ pins.
  Substitute their alternating sums directly into Tag~1's first layer via Lemma~\ref{lem:readout-sub}: expanding $O(m^6 q_1^j)$ pins by width $s\le N^{1/2}$ costs $O(m^6 s q_1^j)=N^{1/2+o(1)}=o(N)$ pins.
  \item \emph{Stage~1C fused coordinate XOR (depth $D_0$):} Feed the short input $(\id{tag}=4', m, C_1, i, x_i)$ ($2m^6$ bits) into Tag~4', which returns $x_i\oplus C_1(i)$ directly.
  This removes the external depth-$2$ XOR completely while preserving $O(Nm^{6j})$ wires (and is never combined with large-width readout substitution).
  \item \emph{Stage~2A bucket $\ORgate$ + unary steps + Stage~2B + Stage~2C (depth $1+1+D_0+D_0$):} After the depth-$1$ bucket $\ORgate$ layer ($O(NL_0)$ pins), materialize \emph{one} layer of unary threshold steps on the $R_2$ blocks per round: since $b^2/R_2=(32U)^2/(1024B)=U^2/B\le 2N$, all $100L_0$ rounds cost at most
  \[
    2(100L_0) R_2 s_2^2 \;=\; 200 L_0 \frac{b^2}{R_2} \;\le\; 400 L_0 N \;=\; O(Nm^6)
  \]
  pins.
  Substituting these alternating sums of width $s_2\le N^{1/2+o(1)}$ into Tag~2 via Lemma~\ref{lem:readout-sub} costs $O(m^6 s_2 q_2^j)=N^{1/2+o(1)}=o(N)$ pins.
  Stage~2C again uses Tag~4' to output $z_{2,i}=x_i\oplus C_2(i)$ directly in depth $D_0$ and $O(Nm^{6j})$ wires.
\end{enumerate}
Summing layer depths gives $1+D_0+D_0+1+1+D_0+D_0=4D_0+3$ (with shared raw-$x$ bus and flag relays costing $O(D_0 N)$ pins).
\end{proof}

\section{Deterministic Compilers}
\label{sec:det-compilers}

\subsection{Three-Stage Base-\texorpdfstring{$K$}{K} Compiler and Hall-Table Redundancy}
\label{sec:base-k}

We first construct the sparse LDPC parity matrix $H_3$ shared by Theorems~\ref{thm:base-k-compiler} and~\ref{thm:fib-compiler}, then prove Theorem~\ref{thm:base-k-compiler} including the exact four-tag clock table and Hall-table elimination.

\begin{lemma}[Sparse LDPC injectivity on the radius-$102B$ ball]
\label{lem:ldpc-H3}
Let $m\ge 4096$, $k=102B$, $K_3=52000Bm$, and $s_3=N/(512B)$.
Choose $K_3$ independent uniform affine permutations $\tau_u$ over $\F_{2^m}$ and independent short masks $(\gamma_u,\delta_u)\in\F_{2^m}^2$, defining row $u$ of $H_3\in\Bit^{K_3\times N}$ by $I_u=\{\tau_u(t) : 0\le t<s_3,\,\langle\delta_u,\gamma_u^t\rangle_{\Bit}=1\}$.
Then $\sum_{u=1}^{K_3}|I_u|\le K_3 s_3 = 101.5625\,Nm < 102Nm$ deterministically, and with probability at least $1-2e^{-17m}$ the kernel satisfies $d_{\min}(\ker H_3)>204B$.
Consequently, fixing one such matrix $H_3$ (seed length $4mK_3=208000Bm^2$ bits), the linear map $z\mapsto H_3 z\bmod 2$ is strictly injective on the radius-$102B$ Hamming ball $X_{102B}(N)$.
\end{lemma}
\begin{proof}
Fix any nonzero $\Delta\in\{0,1\}^N$ of Hamming weight $h\in[1,204B]$.
The hit count $X=|\tau_u([0,s_3))\cap\supp(\Delta)|$ has mean $\mu=hs_3/N=h/(512B)\le 204/512<0.40$ and $\E[X(X-1)]\le\mu^2$ by $2$-transitivity.
By Paley--Zygmund and the independent short mask (probability $\ge\frac{1}{2}(1-s_3/N)>1/4$),
\[
  \Prb[(H_3\Delta)_u=1] \;\ge\; \frac{1}{4}\cdot\frac{\mu}{1+\mu}
  \;=\; \frac{h}{4(512B+h)} \;>\; \frac{h}{2868B}.
\]
Across $K_3=52000Bm$ independent rows, $\Prb[H_3\Delta=0]\le\exp(-(52000/2868)hm)<e^{-18.1hm}$.
Summing over all $1\le h\le 204B$ using $\binom{N}{h}\le 2^{mh}=e^{(\ln 2)mh}$ yields
\[
  \Prb[\exists\Delta\ne 0,\,\wt(\Delta)\le 204B : H_3\Delta=0]
  \;\le\; \sum_{h=1}^{204B} e^{-(18.1-\ln 2)hm} \;<\; 2 e^{-17m} \;\ll\; 1.
\]
If $z,z'\in X_{102B}(N)$ satisfy $H_3 z=H_3 z'$, then $z\oplus z'\in\ker H_3$ has weight $\le 204B$, forcing $z=z'$.
(Note that $d_{\min}(\ker H_3)>204B$ implies injectivity on radius $102B$, not radius $204B$.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:base-k-compiler}]
Run the two-stage circuit-recovery prefix of Proposition~\ref{prop:unfused-prefix} (depth $4D_0+13$) or Proposition~\ref{prop:balanced-prefix} (depth $4D_0+3$), obtaining $(C_2,\mathrm{valid}_1,\mathrm{valid}_2,z_2)$ in $O(Nm^{6j})$ wires.
Fix a good matrix $H_3$ from Lemma~\ref{lem:ldpc-H3}.

\emph{Stage~3A (weight gate and even-base-$K$ parity evaluation, depth $d+1$).}
In parallel at depth~$1$, compute the weight gate $\mathrm{ok\_wt}=\ind[\sum_{i=0}^{N-1}(1-z_{2,i})\ge N-k]$ using one odd-majority gate of $2N-1$ pins ($k$ ones, $N-k-1$ zeros).
Set $K:=2\lceil(k+1)^{1/d}/2\rceil$ (even, $K^d\ge k+1$, $K=O(B^{1/d})$, $K^d=O_d(B)$).
For each row $u\in[K_3]$, write $S_u=\sum_{i\in I_u} z_{2,i}$ ($n_u=|I_u|\le s_3$).
When $\mathrm{ok\_wt}=1$, $0\le S_u\le k<K^d$, so $S_u$ has an exact $d$-digit base-$K$ expansion $S_u=\sum_{r'=0}^{d-1} a_{r'} K^{r'}$ ($a_{r'}\in\{0,\dots,K-1\}$).
For descending levels $r'=d-1,\dots,0$ and digits $t=1,\dots,K-1$, put $R_{r'}:=(K-1)\sum_{r''=r'+1}^{d-1} K^{r''}=K^d-K^{r'+1}$ and compute
\begin{align}
  q_{r',t} &\;=\; \ind\!\left[S_u - \sum_{r''=r'+1}^{d-1} K^{r''}\sum_{t'=1}^{K-1} q_{r'',t'} \;\ge\; t K^{r'}\right] \nonumber \\
           &\;=\; \ind\!\left[S_u + \sum_{r''=r'+1}^{d-1} K^{r''}\sum_{t'=1}^{K-1}(1-q_{r'',t'}) \;\ge\; R_{r'} + t K^{r'}\right].
  \label{eq:base-k-carry}
\end{align}
Repeating each complemented carry $(1-q_{r'',t'})$ exactly $K^{r''}$ times gives $M_{r'}=n_u+R_{r'}$ unsigned literal pins with cutoff $\theta_{r',t}=R_{r'}+tK^{r'}$.
Notice that $M_{r'}-\theta_{r',t}=n_u-tK^{r'}$: whenever $n_u<tK^{r'}$ (for instance on an empty row $n_u=0$), we explicitly \emph{hardwire $q_{r',t}\equiv 0$} (exact because $S_u\le n_u<tK^{r'}$), charging its constant uses downstream; otherwise $1\le\theta_{r',t}\le M_{r'}$, and odd-majority padding uses $2M_{r'}-1\le 2(s_3+K^d)$ pins.
Descending induction confirms $\sum_{t=1}^{K-1} q_{r',t}=a_{r'}$ identically for all $S_u\in[0,K^d-1]$ (including empty rows and $S_u=k$; note that overflow at $S_u=K^d$ would saturate digits, which is why $\mathrm{ok\_wt}$ is essential).
At level $d+1$, because $K$ is \emph{even}, all higher digits $a_{r'}K^{r'}$ ($r'\ge 1$) are even, so
\[
  S_u\bmod 2 \;=\; a_0\bmod 2 \;=\; \ind\!\left[\sum_{t=1}^{K-1}(-1)^{t+1} q_{0,t}\ge 1\right]
\]
is computed in one odd-majority gate of $K-1$ signed literals (already odd with cutoff $K/2$ and zero constant pins, $\le 2(K-1)$ pins).
Summing over all $K_3$ rows (including $O(dN)$ shared $z_2$-relays and $O(d^2 K K_3)=o(N)$ carry relays for strict adjacent layering) costs
\[
  K_3\big(2d(K-1)(s_3+K^d)+2(K-1)\big) + O(dN) \;=\; O\!\left(d\cdot N m\cdot B^{1/d}\right)
\]
literal unit-weight $\MAJ$ pins (since $K_3 s_3<102Nm$ and $K_3 K^d=O_d(B^2 m)=o(N)$ for fixed $d$).

\emph{Stage~3B (Hall-free decision tag vs.\ optional Hall table, depth $D_0$).}
Once $\mathrm{ok\_wt}=1$ holds, $z_2=x\oplus\ttab(C_2)\in X_{102B}(N)$ and $k_3=H_3 z_2\bmod 2$ is exact.
Consider Tag~3 receiving $(\id{tag}=3, m, \id{mod\_m}, C_2, \id{H\_3\_seed}, k_3, \mathrm{valid}_1, \mathrm{valid}_2, \mathrm{ok\_wt})$ padded to $q_3=210000Bm^2$ bits (Table~\ref{tab:tags}).
If any of the three flags is $0$, Tag~3 immediately returns $0$.
Otherwise, it enumerates all $C\in\mathcal{C}_{m^5}$ with $\dist(C,C_2)\le 104B$ and all edit sets $P\subseteq[N]$ of size $|P|\le 2B$ (at most $2^{L_0}(2B+1)N^{2B}=2^{O(Bm)}$ pairs, checked in $\poly(N,B,m)$ time per pair, total runtime $2^{O(Bm)}\le 2^{O(q_3)}$), forms $y=\ttab(C)\oplus\ind_P$, and checks $y$'s lookup bit $z_y[a(y)]=1$, $\wt(y\oplus\ttab(C_2))\le 102B$, and $H_3(y\oplus\ttab(C_2))=k_3$.
Tag~3 outputs the single decision bit $1$ iff at least one such pair $(C,P)$ exists.
\begin{itemize}
  \item \emph{Exactness without Hall tables:} If $x\in Y_{r,m^5}$, then $\mathrm{valid}_1=\mathrm{valid}_2=\mathrm{ok\_wt}=1$ and the true witness pair $(C,P)$ satisfies $\dist(C,C_2)\le 100B<104B$, $\wt(x\oplus\ttab(C_2))\le 102B$, and $H_3(x\oplus\ttab(C_2))=k_3$, so Tag~3 outputs $1$.
  Conversely, if Tag~3 outputs $1$, then $\mathrm{ok\_wt}=1$ guarantees $x\oplus\ttab(C_2)\in X_{102B}(N)$ and $k_3=H_3(x\oplus\ttab(C_2))$, while Tag~3 witnessed a genuine $y\in Y_{r,m^5}$ with $y\oplus\ttab(C_2)\in X_{102B}(N)$ and $H_3(y\oplus\ttab(C_2))=k_3$.
  By Lemma~\ref{lem:ldpc-H3}, $(x\oplus\ttab(C_2))\oplus(y\oplus\ttab(C_2))=x\oplus y\in\ker H_3$ has weight $\le 204B$, forcing $x=y\in Y_{r,m^5}$.
  Notice that multiple circuit/edit descriptions $(C,P)$ of the same word $y$ are completely harmless: Tag~3 accepts on existence of a matching \emph{word}.
  \item \emph{Depth accounting:} With the unfused prefix, computing the single Tag~3 bit (cost $O(q_3^j)=o(N)$ wires) gives depth $(4D_0+13)+(d+1)+D_0=5D_0+d+14$ (or $5D_0+d+15$ with a separate final 4-flag AND).
  With the balanced prefix (Proposition~\ref{prop:balanced-prefix}) and substituting the $K-1$ alternating readout steps $q_{0,t}$ of Stage~3A directly into Tag~3's first layer via Lemma~\ref{lem:readout-sub} (pin expansion factor $O(K)=O(B^{1/d})$ on $O(q_3^j)$ pins, still $o(N)$), Stage~3A needs only $d$ standalone layers, giving total depth $(4D_0+3)+d+D_0=5D_0+d+3$.
  \item \emph{Optional $(102B)$-wise Hall verification table (depth $5D_0+d+18$):} For completeness (and for direct comparison with coordinate-wise verification), choosing $M_H=1024B$ slots and $4m$ independent degree-$<102B$ polynomials $f_1,\dots,f_{4m}$ over $\F_{2^m}$ projected to $\log_2 M_H$ low bits yields exact $(102B)$-wise uniform maps $g_\ell:[N]\to[M_H]$ by Vandermonde rank.
  For every $2\le u\le 102B$, the probability some $u$-subset has $<u$ neighbors is at most
  \[
    \binom{N}{u}\binom{M_H}{u-1}\left(\frac{u-1}{M_H}\right)^{4mu}
    \;\le\; \left[\frac{e^2 N}{M_H}\left(\frac{u}{M_H}\right)^{4m-2}\right]^u
    \;\le\; \left(\frac{e^2}{816}\cdot 2^{-5m}\right)^u,
  \]
  summing to $<2^{-10m}\ll 1$.
  By Hall's marriage theorem~\citep{Hall35}, one fixed advice tuple $(f_1,\dots,f_{4m})$ ($408Bm^2$ bits) yields a deterministic maximum matching~\citep{HK73} placing every $P_2\in X_{102B}(N)$ into $H_{\mathrm{Hall}}[0..M_H-1]$ of $(\text{occupied}, m\text{-bit address})$ pairs.
  Under the Hall-mode format selector in Tag~3 (which additionally receives the $408Bm^2$-bit Hall advice and a bit index; the Hall and $H_3$ seeds total $(408+208000)Bm^2<210000Bm^2$ with room for the remaining fields), Tag~3 outputs the $M_H(m+1)+1$ bits of $H_{\mathrm{Hall}}$ plus a witness-found flag for the first matching word $y$ (or an all-zero dummy table and flag $0$ if no witness exists, wires $O(Bm q_3^j)=o(N)$), and a depth-$4$ Stage~3C verifies $z_{2,i}=\bigvee_{\ell=1}^{4m}[H_{\mathrm{Hall}}[g_\ell(i)]=(1,i)]$ across all $i\in[N]$ and conjoins the result with $(\mathrm{valid}_1,\mathrm{valid}_2,\mathrm{ok\_wt},\text{witness-found})$ in $O(Nm^2)$ pins (depth $5D_0+d+18$).
\end{itemize}

\emph{Single tagged $\classE$-language and magnification threshold.}
Table~\ref{tab:tags} verifies that all four tags run in time $2^{O(q_a)}$ in their own received input length $q_a$ with zero dependence on $d$, so fixing $L_{\mathrm{kern}}\in\classE$ in advance determines one fixed pair $(D_0,j)$ under $\classE\subseteq\TC$ uniformly for all $d\ge 1$.
For any fixed $(D_0,j)$, a lower bound $W_t(Y_{r,m^5})=\Omega(NB^{c_t}/\poly(m))$ at depth $t=5D_0+d+3$ with $d\cdot c_t>1$ refutes $L_{\mathrm{kern}}\in\TC_{D_0}[n^j]$.
Moreover, if an all-depth lower-bound sequence satisfies $\limsup_{t\to\infty} t\cdot c_t>1$, then for \emph{every} candidate pair $(D_0,j)$ we can choose $\varepsilon>0$ and arbitrarily large $t$ with $t\cdot c_t>1+\varepsilon$ and set $d=t-(5D_0+3)$, giving $c_t>(1+\varepsilon)/t>1/d$ for large $t$, so $B^{c_t-1/d}$ eventually dominates every polynomial in $m$.
This contradicts the simulation for each candidate $(D_0,j)$ and implies $\classE\not\subseteq\TC$.
Finally, replacing Stage~3A's even-base-$K$ circuit by $K_3$ internal $\PAR$ gates of fan-in $\le s_3$ uses $\le 102Nm$ internal parity wires at depth~$1$ (total depth $5D_0+15$ unfused Hall-free, or $5D_0+4$ fused).
\end{proof}

\begin{table}[t]
\centering
\caption{Clocked tags of the single $\classE$-language $L_{\mathrm{kern}}$ ($m\ge 4096$, $L_0=\lceil 16m^5\log_2 m\rceil\le m^6<Bm$). All headers include self-delimiting framing, a format selector (distinguishing unfused vs.\ balanced prefix widths and Hall-free vs.\ Hall-table Tag~3), length guards, irreducible field presentations, and a uniform $2^{cn}$ timeout in received length $n$; advice is fixed nonuniformly outside the machine.}
\label{tab:tags}
\footnotesize
\begin{tabularx}{\textwidth}{@{} c r >{\raggedright\arraybackslash}X r @{}}
\toprule
Tag & Padded length $q_a$ & Deterministic work per bit on valid advice & Copies \\
\midrule
1 & $5000Bm$ & Enumerate $\le 2^{L_0}$ codes; evaluate $1000B$ affine masked rows (unfused or balanced width per format selector) in $\poly(N,B,m)$ time per code; return first code within key distance $18B$ ($\log\text{time}=O(L_0+m)=O(q_1)$). & $\le m^6+1$ \\
2 & $4Bm^8$ & Enumerate $\le 2^{L_0}$ codes within $U$ of $C_1$; evaluate $100L_0$ rounds of bucket $\ORgate$s and block masks (unfused or balanced width) on $C'\oplus C_1$; return first code within $2B$ per round ($\log\text{time}=O(q_2)$). & $\le m^6+1$ \\
3 & $210000Bm^2$ & (Base-$K$/Fib) Enumerate $\le 2^{L_0}(2B+1)N^{2B}$ pairs $(C,P)$, test lookup, $\wt\le 102B$, and $H_3$ syndrome (returning the Hall-free decision bit, or indexed Hall-table bits under the Hall selector); or (Bloom) build $U_*$, verify certificate, test $C_2\oplus\ind_{U_*}\in Y_{r,m^5}$ ($\log\text{time}=O(Bm)=O(q_3)$). & $1$ (Hall-free) \\
4 / 4' & $2m^6$ & Topological evaluation of one code $C\in\mathcal{C}_{m^5}$ at address $i$ (returning $C(i)$, or $x_i\oplus C(i)$ for Tag~4') in $\poly(m^6)$ time. & $2N$ total \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Zero-Preserving Fibonacci Compiler (Depth \texorpdfstring{$5D_0+d+2$}{5D\_0+d+2})}
\label{sec:fibonacci-compiler}

We now prove Theorem~\ref{thm:fib-compiler}, replacing Stage~3A's even-base-$K$ circuit by a zero-preserving Fibonacci parity cascade topped by a three-layer even-base-$\sqrt k$ finish.

\begin{proof}[Proof of Theorem~\ref{thm:fib-compiler}]
Keep the balanced prefix of Proposition~\ref{prop:balanced-prefix} (depth $4D_0+3$, $O(Nm^{6j})$ wires), the weight gate $\mathrm{ok\_wt}$ in parallel at depth~$1$, and the sparse LDPC matrix $H_3$ of Lemma~\ref{lem:ldpc-H3}.
Fix any integer $d\ge 3$ and put $\alpha_d:=\frac{1}{2F_{d-2}}$ and $p:=d-3\ge 0$.
For each row $u\in[K_3]$, pad masked-out positions with constant~$0$ inputs so every row receives exactly $s_3=N/(512B)$ Boolean bits $x=(z_{2,i})_{i\in I_u}\in\{0,1\}^{s_3}$ promised to satisfy $\wt(x)\le k=102B$ whenever $\mathrm{ok\_wt}=1$.
Define block sizes $L_i:=\lceil k^{F_i\alpha_d}\rceil$ for $1\le i\le p$ (note $L_i\le\lceil k^{1/2}\rceil\le k$ since $F_i\le F_{d-3}\le F_{d-2}$), and set $n_0:=s_3$, $n_1:=s_3$, and $n_{i+1}:=\lceil n_i/L_i\rceil=\lceil s_3/(L_1\cdots L_i)\rceil$ for $1\le i\le p$ (using the exact ceiling identity $\lceil\lceil a/b\rceil/c\rceil=\lceil a/(bc)\rceil$).

\emph{Step 1: Zero-preserving inductive invariant across Layers $1,\dots,p$.}
Before Layer~$1$, view each raw input bit $x_j$ as a size-$1$ block $[x_j]$ (when $p=0$, i.e., $d=3$, skip directly to Step~2).
Assume inductively that before Layer~$i\in\{1,\dots,p\}$, there are $n_i$ nonempty blocks containing $n_{i-1}$ physical bits in total, where block $a\in[n_i]$ consists of $b_a\ge 1$ bits $q^{(i-1)}_{a,1},\dots,q^{(i-1)}_{a,b_a}\in\{0,1\}$ ($\sum_{a=1}^{n_i} b_a=n_{i-1}$) whose alternating sum (starting positive inside each block)
\[
  p^{(i-1)}_a \;:=\; \sum_{j=1}^{b_a}(-1)^{j+1} q^{(i-1)}_{a,j} \;\in\; \{0,1\}
\]
satisfies $\bigoplus_{a=1}^{n_i} p^{(i-1)}_a=\PAR(x)$ and $\sum_{a=1}^{n_i} p^{(i-1)}_a\le k$.

Partition $[n_i]$ into $n_{i+1}=\lceil n_i/L_i\rceil$ consecutive nonempty superblocks $B^{(i)}_1,\dots,B^{(i)}_{n_{i+1}}$ of sizes $g_b:=|B^{(i)}_b|\le L_i$ ($\sum_b g_b=n_i$).
For each superblock $b$, its integer parity sum
\[
  S^{(i)}_b \;:=\; \sum_{a\in B^{(i)}_b} p^{(i-1)}_a \;=\; \sum_{a\in B^{(i)}_b}\sum_{j=1}^{b_a}(-1)^{j+1} q^{(i-1)}_{a,j} \;\in\; \{0,1,\dots,g_b\}
\]
is a unit-weight signed sum of $m_b:=\sum_{a\in B^{(i)}_b} b_a$ wires from Layer~$i-1$.
Write $P_b=\sum_{a\in B^{(i)}_b}\lceil b_a/2\rceil$ and $Q_b=\sum_{a\in B^{(i)}_b}\lfloor b_a/2\rfloor$ for the positive and negative counts ($P_b+Q_b=m_b$).
Because every block $a\in B^{(i)}_b$ has $b_a\ge 1$ and contributes at least one positive literal ($j=1$), we have $P_b\ge g_b$.
Thus for every $j'\in\{1,\dots,g_b\}$, rewriting $-q=(1-q)-1$ gives threshold $\theta=Q_b+j'$ satisfying $1\le\theta\le Q_b+P_b=m_b$ strictly.
Layer~$i$ computes $q^{(i)}_{b,j'}=\ind[S^{(i)}_b\ge j']$ with one strict-majority gate of exactly $2m_b$ pins ($m_b-\theta+1$ ones and $\theta-1$ zeros).
The resulting outputs form $S^{(i)}_b$ ones followed by zeros, so $p^{(i)}_b:=\sum_{j'=1}^{g_b}(-1)^{j'+1} q^{(i)}_{b,j'}=S^{(i)}_b\bmod 2\in\{0,1\}$ satisfies $p^{(i)}_b\le S^{(i)}_b$ (zero-preservation: $S^{(i)}_b=0\implies p^{(i)}_b=0$).
Summing over $b$ yields $\sum_{b=1}^{n_{i+1}} p^{(i)}_b\le\sum_{b=1}^{n_{i+1}} S^{(i)}_b=\sum_{a=1}^{n_i} p^{(i-1)}_a\le k$, $\bigoplus_b p^{(i)}_b=\PAR(x)$, and $\sum_b g_b=n_i$, maintaining the full invariant.

\emph{Layer-$i$ pin bound:} Summing $2m_b$ over $j'\in[g_b]$ and all superblocks $b$ gives
\[
  \sum_{b=1}^{n_{i+1}} 2 g_b m_b \;\le\; 2 L_i \sum_{b=1}^{n_{i+1}} m_b \;=\; 2 L_i n_{i-1}.
\]
For $i=1,2$, $n_{i-1}=s_3$ and $L_i=\lceil k^{\alpha_d}\rceil\le 2k^{\alpha_d}$, costing at most $4 s_3 k^{\alpha_d}$ pins.
For $3\le i\le p$, using the exact Fibonacci sum identity $\sum_{h=1}^{i-2} F_h = F_i - 1$ together with $L_h\ge k^{F_h\alpha_d}$ (no rounding loss in the denominator) and $\lceil x\rceil\le x+1$:
\[
  2 L_i n_{i-1} \;=\; 2 L_i \left\lceil\frac{s_3}{L_1\cdots L_{i-2}}\right\rceil
  \;\le\; 2\big(2 k^{F_i\alpha_d}\big)\left(\frac{s_3}{k^{(F_i-1)\alpha_d}} + 1\right)
  \;\le\; 4 s_3 k^{\alpha_d} + 4 k^{1/2}.
\]

\emph{Step 2: Three-layer even-base-$\sqrt k$ finish (Layers $p+1, p+2$, and fused readout).}
Set $K:=2\lceil\sqrt{k+1}/2\rceil$ (even, $K^2\ge k+1$, $K\le 4\sqrt k$).
Write the final signed sum as $S_{\mathrm{top}}:=\sum_{a=1}^{n_{p+1}} p^{(p)}_a\in[0,k]\subseteq[0,K^2-1]$ on $n_p=P_{\mathrm{top}}+Q_{\mathrm{top}}$ physical wires from Layer~$p$ (taking $n_0=s_3$ when $d=3$).
\begin{itemize}
  \item \emph{Layer $p+1$:} Compute high carries $q^{\mathrm{hi}}_t=\ind[S_{\mathrm{top}}\ge tK]$ ($1\le t\le K-1$; cutoff $Q_{\mathrm{top}}+tK$, hardwired to $0$ if $tK>P_{\mathrm{top}}$) plus $n_p$ identity relays carrying the $n_p$ inputs to Layer $p+2$: at most $2 K n_p$ pins total.
  \item \emph{Layer $p+2$:} Compute low unary steps $q^{\mathrm{lo}}_t=\ind[S_{\mathrm{top}}-K\sum_{t'=1}^{K-1} q^{\mathrm{hi}}_{t'}\ge t]$ ($1\le t\le K-1$) using $R:=K(K-1)$ repeated complemented carries $(1-q^{\mathrm{hi}}_{t'})$ per gate (cutoff $Q_{\mathrm{top}}+R+t$ on $n_p+R$ literals, hardwired to $0$ if $t>P_{\mathrm{top}}$): at most $2(K-1)(n_p+R)$ pins total.
  Notice that $q^{\mathrm{lo}}_1\ge\dots\ge q^{\mathrm{lo}}_{K-1}$ is \emph{always} a monotone prefix (even if $S_{\mathrm{top}}\ge K^2$ off-promise), and when $\mathrm{ok\_wt}=1$, because $K$ is even, $\sum_{t=1}^{K-1}(-1)^{t+1} q^{\mathrm{lo}}_t=(S_{\mathrm{top}}\bmod K)\bmod 2=S_{\mathrm{top}}\bmod 2=\PAR(x)$.
  \item \emph{Fused readout (or standalone Layer $p+3$):} In the standalone version, Layer $p+3$ computes the alternating readout in $2(K-1)$ pins, giving Stage~3A depth $p+3=d$.
  In the balanced-prefix Hall-free version, we omit standalone Layer $p+3$ and substitute the alternating sums $\sum_{t=1}^{K-1}(-1)^{t+1} q^{\mathrm{lo}}_t$ directly into Layer~$1$ of Tag~3 via Lemma~\ref{lem:readout-sub} (multiplying Tag~3's $O(q_3^j)$ pins by $O(K)=O(\sqrt B)$, still $N^{o(1)}=o(N)$).
\end{itemize}
To check the exponent in Layers $p+1, p+2$: for $d=3$ ($p=0$), $\alpha_3=1/(2F_1)=1/2$ and $Kn_0\le 4s_3 k^{1/2}$; for $d\ge 4$ ($p\ge 1$), the denominator of $n_p=\lceil s_3/(L_1\cdots L_{d-4})\rceil$ has exponent sum $\sum_{h=1}^{d-4} F_h = F_{d-2}-1$ (empty sum $0=F_2-1$ at $d=4$), so
\[
  \frac{K}{L_1\cdots L_{d-4}} \;\le\; 4 k^{\frac{1}{2} - (F_{d-2}-1)\alpha_d}
  \;=\; 4 k^{\frac{F_{d-2}-(F_{d-2}-1)}{2 F_{d-2}}} \;=\; 4 k^{\alpha_d}.
\]
Hence Layers $p+1, p+2$ cost $O(s_3 k^{\alpha_d} + k^{3/2})$ pins per row.

\emph{Step 3: Totals and depth table.}
Summing over all $K_3=52000Bm$ rows ($K_3 s_3<102Nm$, $K_3 k^{3/2}=O(B^{5/2}m)=o(N)$) and combining with Proposition~\ref{prop:balanced-prefix} yields scheduled depth $t=(4D_0+3)+(d-1)+D_0=5D_0+d+2$ (padding with identity relays to exact depth $t$ if $d_{\mathrm{out}}<t$) and $O(dNmB^{\alpha_d}+Nm^{6j})$ wires (see Table~\ref{tab:depths} for all architectural depth variants).
Finally, at padded scheduled depth $t=5D_0+d+2$, Binet's formula gives $\alpha_d=\frac{\sqrt 5}{2}\varphi^{5D_0+4}\varphi^{-t}(1+o(1))$, so any lower bound with $2F_{d-2}c_t>1$ refutes the fixed simulation $L_{\mathrm{kern}}\in\TC_{D_0}[n^j]$, while $\limsup_{t\to\infty}\varphi^t c_t=\infty$ provides such a $d\ge 3$ for every candidate pair $(D_0,j)$ and arbitrarily large dyadic $N$, forcing $\classE\not\subseteq\TC$.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact compiled depths of the deterministic Fibonacci compiler (Theorem~\ref{thm:fib-compiler}, $d\ge 3$, wires $O(dNmB^{1/(2F_{d-2})}+Nm^{6j})$) and randomized Bloom compiler (Theorem~\ref{thm:bloom-compiler}, wires $O(Nm^{6j})$) across architectural simplifications ($m\ge 4096$).}
\label{tab:depths}
\footnotesize
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}X r r @{}}
\toprule
Compiler architecture & Fibonacci (Thm.~\ref{thm:fib-compiler}) & Bloom (Thm.~\ref{thm:bloom-compiler}) \\
\midrule
Unfused prefix + Hall table + coordinate equality check & $5D_0+d+17$ & $5D_0+18$ \\
Unfused prefix + Hall-free decision tag + separate flag AND & $5D_0+d+14$ & $5D_0+15$ \\
Unfused prefix + flags absorbed into Hall-free decision tag & $5D_0+d+13$ & $5D_0+14$ \\
Unfused prefix + readout substitution into Tag~3 & $5D_0+d+12$ & $5D_0+14$ \\
\textbf{Balanced prefix (Prop.~\ref{prop:balanced-prefix}) + all fusions} & $\mathbf{5D_0+d+2}$ & $\mathbf{5D_0+4}$ \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Pure Non-Parity Hardware Peeling and Block-Compressed Fibonacci}
\label{sec:peeling-and-blockfib}

We give the two deterministic sketches of Theorem~\ref{thm:peeling-and-blockfib}.
The first records singleton bucket addresses. The second compresses blocks
before applying a disjunct matrix.

\begin{proof}[Proof of Theorem~\ref{thm:peeling-and-blockfib}]
\emph{Part~(a): Hardware expander peeling and one-round adversary ceiling.}
Fix $q\ge 1$ ($d=2q-1$), set $M_0:=2^{\lceil\log_2(4k^2)\rceil}\in[4k^2,8k^2)$, and set $D:=\lfloor\frac{3m}{\log_2 k}k^{1/q}\rfloor+1=\Theta(\sqrt m\,k^{1/q})$ (strictly exceeding $\frac{3m}{\log_2 k}k^{1/q}$).
For each round $t\in\{1,\dots,q\}$, draw $D$ independent uniform polynomials $h_{t,1},\dots,h_{t,D}\in\F_{2^m}[X]$ of degree $<k$ (i.e., $k$ independent uniform coefficients in $\F_{2^m}$ per polynomial; total advice length $qDkm=\poly(B,m)$ bits) and map $i\in[N]$ to bucket $(\ell,h_{t,\ell}(i)\bmod M_0)$ in $D$ disjoint tables of $M_0$ buckets each.
Start from $z^{(0)}=z\in X_k(N)$.
In Round~$t$:
\begin{itemize}
  \item \emph{Layer $2t-1$ (singleton detection, $\ORgate$-IDs, and relays):} For each bucket $u\in[DM_0]$ with incident set $I_u$, compute $b^{(t)}_{u,1}=\ind[\sum_{i\in I_u} z^{(t-1)}_i\ge 1]$, $b^{(t)}_{u,2}=\ind[\sum_{i\in I_u} z^{(t-1)}_i\ge 2]$, and $c^{(t)}_{u,a}=\ind[\sum_{i\in I_u,\,\mathrm{bit}_a(i)=1} z^{(t-1)}_i\ge 1]$ ($0\le a<m$, hardwiring constant $0$ whenever a gate's variable count is below its threshold).
  For strict adjacent layering, include $N$ identity relays carrying $z^{(t-1)}$ to Layer~$2t$ whenever $t<q$ (total $(q-1)N$ data relays across all rounds), and forward each round $t$'s $DM_0(m+2)$ output bits across the remaining $2(q-t)$ layers to Layer~$2q-1$ via identity relays (total $\sum_{t=1}^{q-1} 2(q-t)DM_0(m+2)=q(q-1)DM_0(m+2)$ output relays).
  The bucket gates in Layer~$2t-1$ use at most $2(m+2)DN$ pins, in addition to the relays just counted.
  Whenever bucket $u$ is a singleton ($b^{(t)}_{u,1}=1, b^{(t)}_{u,2}=0$), $c^{(t)}_{u,0..m-1}$ yields the exact address of the unique active coordinate in $I_u$.
  \item \emph{Layer $2t$ (hardware peeling, omitted at $t=q$ where the final residual $z^{(q)}$ is conceptual):} For each $i\in[N]$, compute
  \[
    z^{(t)}_i \;=\; z^{(t-1)}_i \;\land\; \bigwedge_{\ell=1}^D b^{(t)}_{(\ell,h_{t,\ell}(i)\bmod M_0),\,2}
  \]
  in one odd-majority gate of $2(D+1)-1$ pins ($\le 2(D+1)N$ pins total).
  Thus $\supp(z^{(t-1)})=S_t\sqcup\supp(z^{(t)})$, where every element of $S_t$ lies in a singleton bucket of Round~$t$.
\end{itemize}

\emph{Shrinking analysis:} Define $k_0=k$ and $k_t:=\lfloor\frac{3m}{D\log_2 k}k_{t-1}\rfloor$ ($1\le t\le q$).
Fix round $t$.
If $k_{t-1}=0$, then $X_0(N)=\{0^N\}$ has empty remainder deterministically (stopping the tail calculation with failure probability $0$).
Otherwise $1\le k_{t-1}\le k$; fix any $S\subseteq[N]$ of size $s\le k_{t-1}$ and any $R\subseteq S$ of size $\tau:=k_t+1$.
Because the polynomial coefficients are independent and uniform of degree $<k$ and $s\le k$, Vandermonde full rank guarantees that the $Ds$ bucket images of $S$ are exact independent uniform draws in $[M_0]$.
Expose all edges of $S\setminus R$, then scan the $D\tau$ edges of $R$ in fixed order.
If $R\subseteq S_{\mathrm{rem}}$, let $E_{\mathrm{ext}}$ be the edges of $R$ hitting $\Gamma(S\setminus R)$ ($\le k$ occupied buckets per table) and $E_{\mathrm{int}}=D\tau-E_{\mathrm{ext}}$ the remainder.
Every bucket outside $\Gamma(S\setminus R)$ hit by $R$ must be hit at least twice by $R$, so at least $\lceil E_{\mathrm{int}}/2\rceil$ edges of $R$ hit a bucket already touched by an earlier edge of $R$ ($\le\tau\le k$ buckets per table).
Hence at least $E_{\mathrm{ext}}+\lceil E_{\mathrm{int}}/2\rceil\ge\lceil D\tau/2\rceil$ edges of $R$ collide with $\le k$ already-occupied buckets, each with probability $\le k/M_0\le 1/(4k)$.
Thus
\[
  \Prb[R\subseteq S_{\mathrm{rem}}]
  \;\le\; \binom{D\tau}{\lceil D\tau/2\rceil}\left(\frac{1}{4k}\right)^{\lceil D\tau/2\rceil}
  \;\le\; 2^{D\tau}(4k)^{-D\tau/2} \;=\; k^{-D\tau/2}.
\]
Summing over $s\in[\tau,k_{t-1}]$, $\binom{N}{s}\le 2^{mk_{t-1}}$, and $\binom{s}{\tau}\le 2^{k_{t-1}}$ yields
\[
  \Prb[\exists S\in X_{k_{t-1}} : |S_{\mathrm{rem}}|\ge\tau]
  \;\le\; k_{t-1}\cdot 2^{(m+1)k_{t-1}-\frac{1}{2}D\tau\log_2 k}
  \;<\; k_{t-1}\cdot 2^{-0.49 m k_{t-1}} \;<\; 1
\]
because $\tau>\frac{3m}{D\log_2 k}k_{t-1}$ and $k_{t-1}\le 102 B<2^{0.49 m}$ for $m\ge 4096$.
Choosing a good polynomial bank \emph{separately} for each round $t=1,\dots,q$ (rather than union-bounding across rounds) yields fixed good advice guaranteeing $\wt(z^{(t)})\le k_t$ for all $z\in X_k(N)$ and all $t\le q$.
Because $D>\frac{3m}{\log_2 k}k^{1/q}$ strictly, $k_q\le\lfloor k\cdot(\frac{3m}{D\log_2 k})^q\rfloor=0$, so the conceptual final residual $z^{(q)}\equiv 0$ and $\supp(z)=\bigsqcup_{t=1}^q S_t$ is uniquely recovered (efficiently evaluable given the fixed good advice) in depth $2q-1$; since $q(q-1)DM_0(m+2)=O_q(B^{2+1/q}m^{5/2})=o_q(N)$ for fixed $q$, the total pin count including all data and output relays is $O_q(DNm)=O_q(Nm^{3/2}k^{1/q})$.

\emph{One-round adversary ceiling:} Given any bipartite graph $G=([N],[M_0],E)$ with left degrees at most $D$, no private buckets, and $k\le N$, put $t_0=\lfloor k/(D+1)\rfloor$ and greedily construct $R=\{i_1,\dots,i_{t_0}\}$ and $S\supseteq R$: at step $a\le t_0$, pick any $i_a\in[N]\setminus S$ and, for each $u\in\Gamma(i_a)$, pick one $j_{a,u}\in I_u\setminus\{i_a\}$ (which exists since $|I_u|\ge 2$), adding $i_a$ and all $j_{a,u}$ to $S$.
Then $|S|\le t_0(D+1)\le k$ and every $i_a\in R$ satisfies $\deg_S(u)\ge 2$ for all $u\in\Gamma(i_a)$, forcing $|S_{\mathrm{rem}}|\ge\lfloor k/(D+1)\rfloor$.
(Notice that the unrestricted ordered / prefix-$\ORgate$ extension is false: pairing $[N]$ and assigning each pair two buckets in opposite orders gives $D=2$, no private buckets, and peels every support completely in one round. The same one-round bound $\lfloor k/(D+1)\rfloor$ holds for ordered bucket peeling under the extra hypothesis that at least $\lfloor k/(D+1)\rfloor$ distinct sites are never first in any incident bucket, choosing those sites in advance and adding one strictly earlier predecessor per incident bucket. Moreover, this is a one-round obstruction; deducing a multi-round lower bound would require a single input surviving across rounds rather than separate per-round bad supports.)

\emph{Part~(b): Multi-stage block-compressed Fibonacci + $\ORgate$-disjunct.}
Fix $d\ge 3$, put $\alpha:=1/F_d$, $K_a:=\lceil k^{F_a\alpha}\rceil$ for $1\le a\le d-2$ ($K_0:=1$), $N_0:=N$, and $k_0:=k$.
We execute the multi-stage block construction for all $m\ge m_0(d)$ large enough that $L_a\le N_{a-1}$ and $q_0\le N$ at every stage $1\le a\le d-2$ (for the finitely many remaining lengths $4096\le m<m_0(d)$, output the input $z$ itself padded through $d-1$ layers of identity relays in $dN$ pins, absorbed into the $d$-dependent constants in $O_d(Nm^{2d-3}k^{1/F_d})$ and $M=O_d(k^2m^{2d-2})$).
For $m\ge m_0(d)$, inductively at stage $a\in\{1,\dots,d-2\}$, set $L_a:=2^{\lceil\log_2(512 k_{a-1} K_a)\rceil}\in[512 k_{a-1} K_a, 1024 k_{a-1} K_a)$ and partition $[N_{a-1}]$ into $\lceil N_{a-1}/L_a\rceil$ disjoint blocks of size $L_a$ (padding the last block with zeros).
On $[L_a]$, draw one shared affine-permutation + short-mask matrix $H^{(a)}\in\Bit^{M_a\times L_a}$ with $M_a:=6000 k_{a-1}\lceil\log_2 L_a\rceil$ rows of sample width $K_a$ over $\F_{L_a}$ (advice length $O(M_a m)=\poly(B,m)$).
For every nonzero difference of weight $h\in[1,2k_{a-1}]$, $\mu=hK_a/L_a\in[h/(1024 k_{a-1}), 1/256]$, so Paley--Zygmund + short mask detects it with probability $\ge\frac{h}{4200 k_{a-1}}$, giving union bound $\sum_{h=1}^{2k_{a-1}}\binom{L_a}{h}e^{-(6000/4200)h\log_2 L_a}\ll 1/2$ and hence $d_{\min}(\ker H^{(a)})>2k_{a-1}$ (injective on $X_{k_{a-1}}(L_a)$).
For each coordinate the unmasked sample degree is a sum of independent
indicators of mean total $\mu=M_a K_a/L_a<12\lceil\log_2 L_a\rceil$.
Writing $\ell=\lceil\log_2 L_a\rceil$, the Chernoff bound and a union bound
give probability at most $L_a(e/3)^{36\ell}<1/2$ that any unmasked degree
exceeds $36\ell$. Masking can only decrease these degrees.
Fixing a good matrix $H^{(a)}$ as nonuniform advice, the blockwise syndrome vector $z^{(a)}\in\{0,1\}^{N_a}$ has length $N_a=\lceil N_{a-1}/L_a\rceil M_a=O(N_{a-1}\frac{\log L_a}{K_a})$ and weight $\wt(z^{(a)})\le k_a:=36\lceil\log_2 L_a\rceil k_{a-1}$.

Layer~$a\in\{1,\dots,d-2\}$ keeps Stage~$a-1$'s $K_{a-1}$ unary bits per coordinate uncollapsed: masked-out sample positions in a row of $H^{(a)}$ are explicitly padded with constant-$0$ dummy blocks of size~$1$ (each contributing one positive constant-$0$ literal, so even an empty mask $\delta=0$ has $n_{\mathrm{pos}}\ge K_a$ and at most $K_a K_{a-1}$ incoming wires, hardwiring any cutoff exceeding the active variable range to $0$ while charging the padded pins), outputting its $K_a$ unary steps directly in one literal $\MAJ$ layer at cost $\le 2 N_a K_a(K_a K_{a-1})=O_d(N_{a-1}m K_a K_{a-1})=O_d\big(Nm^a K_a/(K_1\cdots K_{a-2})\big)=O_d(Nm^a k^\alpha)$ pins (using $\sum_{h=1}^{a-2} F_h=F_a-1$).
Layer~$d-1$ collapses each of the $N_{d-2}$ alternating sums to its single parity bit in $2 N_{d-2} K_{d-2}=O_d(Nm^{d-2})$ pins, leaving $N_{d-2}=O_d\big(Nm^{d-2}/(K_1\cdots K_{d-2})\big)=O_d(Nm^{d-2}k^{-(F_d-1)\alpha})$ bits of weight $\le k_{d-2}=O_d(k m^{d-2})$ (using $\sum_{h=1}^{d-2} F_h=F_d-1$).
Finally, Layer~$d$ applies a zero-advice Kautz--Singleton $(k_{d-2})$-disjunct $\ORgate$ matrix~\citep{KS64}: pick a prime power $q_0\in[2 k_{d-2}\ell_0, 4 k_{d-2}\ell_0]$ with $\ell_0=\lceil\log_2 N_{d-2}/\log_2(2k_{d-2})\rceil\le m$, map each coordinate $j\in[N_{d-2}]$ to a distinct polynomial $P_j\in\F_{q_0}[X]$ of degree $<\ell_0$, and index $M=q_0^2=O_d(k^2 m^{2d-2})$ rows by $(u,v)\in\F_{q_0}^2$ with entry $1$ iff $P_j(u)=v$.
For any fixed competing set $T$ of at most $k_{d-2}$ other indices ($j\notin T$), their polynomials agree with $P_j$ in at most $k_{d-2}(\ell_0-1)<q_0$ evaluations, so $P_j$ has a row $1$-entry not covered by $T$ (a private row relative to $T$), making the matrix exact $(k_{d-2})$-disjunct with column weight $q_0=O_d(k_{d-2}\sqrt m)=O_d(k m^{d-3/2})$.
Here $\ell_0=O(\sqrt m)$ because $\log_2(2k_{d-2})\ge\sqrt m$ and, for
fixed $d$ and large $m$, the ratios $N_a/N_{a-1}=O(m/K_a)$ are below one.
Layer~$d$ thus costs $2 q_0 N_{d-2}=O_d(Nm^{2d-3} k^{1-(F_d-1)\alpha})=O_d(Nm^{2d-3} k^{1/F_d})$ pins.
Composing injective maps preserves exact injectivity on $X_k(N)$, yielding a deterministic sketch with fixed good advice, efficiently evaluable given that advice.
\end{proof}

\section{Randomized Bloom Compiler}
\label{sec:bloom}

We now prove Theorem~\ref{thm:bloom-compiler}, eliminating $B$ completely from the wire count at depth $5D_0+4$ without parity gates.
We first isolate a subtle soundness pitfall: why simply deleting the Hall table without a uniqueness certificate fails for an $\ORgate$ Bloom filter, and how our certified decision tag closes it with zero false positives for \emph{every} seed.

\begin{proof}[Proof of Theorem~\ref{thm:bloom-compiler}]
Keep the balanced deterministic two-stage recovery prefix of Proposition~\ref{prop:balanced-prefix} (depth $4D_0+3$, $O(Nm^{6j})$ wires, using fixed good advice independent of the Bloom seed $s$).
On any $x\in Y_{r,m^5}$, $\mathrm{valid}_1=\mathrm{valid}_2=1$ and $z_2=x\oplus\ttab(C_2)$ satisfies $\wt(z_2)\le k=102B$.

\emph{Stage~3A (depth-$1$ affine $\ORgate$ Bloom filter).}
Set $M_3:=10000Bm$ and $s_B:=\lfloor N/(204B)\rfloor$.
Draw a uniform $2mM_3$-bit seed $s=((a_u,b_u))_{u\in[M_3]}\in(\F_{2^m}^2)^{M_3}$; to avoid invalid zero multipliers without discarding whole seeds, deterministically map $a_u=0\mapsto 1$ independently per row in both the wiring and Tag~3, defining the affine permutation $\tau_u(t)=a'_u t+b_u$ ($a'_u=\ind[a_u=0]+a_u\in\F_{2^m}^\times$) and row support $I_u=\tau_u([0,s_B))$.
Compute $k_{3,u}=\bigvee_{i\in I_u} z_{2,i}=\ind[\sum_{i\in I_u} z_{2,i}\ge 1]$ in depth~$1$ ($2s_B$ literal unit-weight $\MAJ$ pins per row).
Total Stage~3A pins are $2M_3 s_B\le\frac{20000}{204}Nm<99Nm=O(Nm)$, with zero $B$-factor and zero parity gates.

\emph{Why naive Hall deletion fails on Bloom.}
Suppose Tag~3 merely checked whether there exists some $y\in Y_{r,m^5}$ with $\wt(y\oplus\ttab(C_2))\le k$ matching $k_3$, without a coordinate-equality check or uniqueness certificate.
Take $x=0^N\notin Y_{r,m^5}$ and $y=e_{N/2}\in Y_{r,m^5}$ (passing lookup at $a=0$ with center $C\equiv 0$).
Because Proposition~\ref{prop:unfused-prefix}'s completeness argument applies to every word within distance $2B$ of a center in $\mathcal{C}_{m^5}$ irrespective of its lookup bit, on $x=0^N$ the prefix outputs $\mathrm{valid}_1=\mathrm{valid}_2=1$ and a center $C_2$ with $\dist(0^N,\ttab(C_2))\le 100B$, whence $\dist(y,\ttab(C_2))\le 100B+1\le 102B$.
On a degenerate seed where every row uses the identity permutation $\tau_u(t)=t$, no row contains coordinate $N/2\ge s_B$, so $x\oplus\ttab(C_2)$ and $y\oplus\ttab(C_2)$ produce identical $\ORgate$ keys $k_3$, causing an uncertified existence tag to falsely accept $x$.

\emph{Stage~3B (certified Hall-free decision tag, depth $D_0$).}
Feed $(\id{tag}=\id{3\_bloom},\allowbreak m,\allowbreak \id{mod\_m},\allowbreak C_2,\allowbreak s,\allowbreak k_3,\allowbreak \mathrm{valid}_1,\allowbreak \mathrm{valid}_2)$ (padded length $q_3=210000Bm^2$ bits; note $|s|=20000Bm^2$ and $|k_3|=10000Bm$) into Tag~3.
If $\mathrm{valid}_1=0$ or $\mathrm{valid}_2=0$, output $0$.
Otherwise, Tag~3 performs the following deterministic certificate procedure:
\begin{enumerate}
  \item Form the candidate residual support $U_*:=[N]\setminus\bigcup_{u:\,k_{3,u}=0} I_u$ by scanning the $M_3$ explicit rows (time $\poly(N)$).
  \item Verify two certificate conditions: (i) $H_{\mathrm{OR}}(s)\cdot_{\mathrm{OR}}\ind_{U_*}=k_3$; and (ii) for every $i\in U_*$, there exists a positive row $u$ ($k_{3,u}=1$) such that $I_u\cap U_*=\{i\}$.
  If either condition fails, output $0$.
  \item Form the single candidate word $y:=\ttab(C_2)\oplus\ind_{U_*}$, test $y$'s lookup bit $z_y[a(y)]=1$, and enumerate $\mathcal{C}_{m^5}$ to test whether $\exists C\in\mathcal{C}_{m^5}$ with $\dist(y,\ttab(C))\le 2B$.
  Output $1$ iff both hold.
\end{enumerate}
Total runtime is $2^{O(L_0+m)}\poly(B,m)\le 2^{O(m^6)}\le 2^{O(q_3)}$, so this decision bit belongs to $L_{\mathrm{kern}}\in\classE$ and costs $O(q_3^j)=N^{o(1)}=o(N)$ wires at depth $D_0$.
Because $s$ is an explicit input to the fixed tagged circuit, the same depth-$D_0$, $O(q_3^j)$-wire circuit serves every seed $s$ simply by hardwiring $s$.
Total depth is $(4D_0+3)+1+D_0=5D_0+4$, and total wires are $O(Nm^{6j})$.
(Retaining the unfused prefix and optional Hall table gives depth $5D_0+18$ as in Table~\ref{tab:depths}.)

\emph{Proof of zero false positives for every seed $s$.}
Suppose $C_s(x)=1$ for some $x\in\{0,1\}^N$ and any seed $s$.
Then Step~2 succeeded, so $H_{\mathrm{OR}}(s)\cdot_{\mathrm{OR}}\ind_{U_*}=k_3=H_{\mathrm{OR}}(s)\cdot_{\mathrm{OR}} z_2$.
For every $j\notin U_*$, some zero row $u$ ($k_{3,u}=0$) contains $j$, forcing $z_{2,j}=0$ and hence $\supp(z_2)\subseteq U_*$.
For every $i\in U_*$, Step~2(ii) supplies a positive row $u$ ($k_{3,u}=1$) with $I_u\cap U_*=\{i\}$; since $\supp(z_2)\subseteq U_*$, $\bigvee_{j\in I_u} z_{2,j}=k_{3,u}=1$ forces $z_{2,i}=1$.
Therefore $\supp(z_2)=U_*$ uniquely among \emph{all $2^N$ binary vectors}, so $y=\ttab(C_2)\oplus\ind_{U_*}=\ttab(C_2)\oplus z_2=x$, and Step~3 certified $x=y\in Y_{r,m^5}$.

\emph{Proof of false-negative probability $<N^{-34}$ per fixed $x\in Y_{r,m^5}$.}
Fix $x\in Y_{r,m^5}$ and put $T:=\supp(z_2)$ ($|T|\le 102B$, fixed before drawing $s$).
Call row $u$ a \emph{witness} for coordinate $i\in[N]$ if $i\in I_u$ and $I_u\cap(T\setminus\{i\})=\varnothing$ (for $i\notin T$ this means $i\in I_u$ and $k_{3,u}=0$; for $i\in T$ this means $I_u\cap T=\{i\}$ and $k_{3,u}=1$).
Whenever every $i\in[N]$ has at least one witness row, $U_*=T$, both certificate conditions (i)--(ii) hold, and Step~3 accepts $y=x\in Y_{r,m^5}$.

On a uniform nonzero multiplier $a_u\in\F_{2^m}^\times$ (which occurs with probability $1-1/N$ per row), exact $2$-transitivity gives
\begin{align*}
  \Prb[i\in I_u \land I_u\cap(T\setminus\{i\})=\varnothing \mid a_u\ne 0]
  &\;\ge\; \frac{s_B}{N}\left(1 - |T\setminus\{i\}|\frac{s_B-1}{N-1}\right) \\
  &\;\ge\; \frac{1}{205B}\left(1-\frac{102B}{204B}\right)
   \;=\; \frac{1}{410B},
\end{align*}
using $N\ge 204\cdot 205 B$ (Lemma~\ref{lem:m0-cutoff}(b)) and $(s_B-1)/(N-1)<s_B/N\le 1/(204B)$.
Under the remapped uniform seed $s$, each row is an independent witness for $i$ with probability at least $(1-1/N)/(410B)$.
Union-bounding over all $N=2^m$ coordinates (no independence across sites is required) yields
\[
  \Prb_s[C_s(x)=0]
  \le N\!\left(1-\frac{1-1/N}{410B}\right)^{10000Bm}
  \le 2^m \exp\!\left(-\big(1-\tfrac{1}{N}\big)\frac{10000}{410}m\right)
  < 2^{-34m} = N^{-34},
\]
since $(1-2^{-4096})\frac{10000}{410\ln 2}>35.18>35$.

\emph{Yao averaging corollary.}
For any fixed family of distributions $\mu_N$ on $\{0,1\}^N$ oblivious to $s$, swapping expectations~\citep{Yao77} gives
\[
  \E_s\,\Prb_{x\sim\mu_N}[C_s(x)\ne Y_{r,m^5}(x)]
  \;=\; \E_{x\sim\mu_N}\,\Prb_s[C_s(x)\ne Y_{r,m^5}(x)]
  \;\le\; N^{-34},
\]
so there exists a deterministic seed $s^*$ (which may depend on $\mu_N$) with $\Prb_{x\sim\mu_N}[C_{s^*}(x)\ne Y_{r,m^5}(x)]\le N^{-34}$.
(Notice why this does not contradict circuit-adaptive lower-bound grids: a distribution chosen \emph{after} inspecting $C_{s^*}$ is outside Yao's averaging hypothesis; conversely, derandomizing Theorem~\ref{thm:bloom-compiler} by a naive union bound over all $|Y_{r,m^5}|=2^{\Theta(Bm)}$ members would require $\Theta(B)$ independent Bloom copies---sharing the deterministic two-stage prefix yields $O(Nm^{6j}+NBm)$ wires rather than duplicating the prefix $B$ times, restoring the $\Theta(NBm)$ wire term consistent with Theorem~\ref{thm:depth123-lbs}(a).)
\end{proof}

\section{Parity Projection and Shallow Threshold Lower Bounds}
\label{sec:lowerbounds}

The projection in Theorem~\ref{thm:proj-winwin}(a) explains how lower
bounds for sparse parity transfer to the lookup problem. Part~(b) uses
an injective sketch to compile both problems under a simulation hypothesis.
The shallow lower bounds themselves require no simulation.

\subsection{Parity Projection and Compilation from an Injective Sketch}
\label{sec:proj-winwin}

\begin{proof}[Proof of Theorem~\ref{thm:proj-winwin}]
\emph{Part~(a).}
Fix $m\ge 4096$, $n_0=|G_0|=\lfloor N/(2r)\rfloor$, and $k_0=2B-1$.
Set $x[N/2+2^{r-1}]=1$ and $x_i=0$ for every coordinate $i\in[N]\setminus(G_0\cup\{N/2+2^{r-1}\})$, leaving $y:=x|_{G_0}\in\{0,1\}^{n_0}$ free.
Because the identically zero circuit $C\equiv 0$ lies in $\mathcal{C}_{m^5}$, every $y\in X_{2B-1}(n_0)$ satisfies $\wt(x)=\wt(y)+1\le 2B$, so $\dist(x,\ttab(0))\le 2B$ automatically holds.
All remaining groups $G_1,\dots,G_{r-1}$ are identically zero, so the MSB-first address is $a(x)=(\PAR_{n_0}(y),0,\dots,0)$, equal to $2^{r-1}$ when $\PAR_{n_0}(y)=1$ (where $z[2^{r-1}]=x[N/2+2^{r-1}]=1$) and $0$ when $\PAR_{n_0}(y)=0$ (where $z[0]=x[N/2]=0$, since $r\ge 1\implies 2^{r-1}\ne 0$).
Thus $x\in Y_{r,m^5}\iff\PAR_{n_0}(y)=1$ for every $y\in X_{2B-1}(n_0)$, giving $W_{\mathcal{C}}(Y_{r,m^5})\ge W_{\mathcal{C}}(P_{n_0,2B-1})$ for any class $\mathcal{C}$ closed under wire-monotone constant substitution (fixing input constants without increasing wire count, which holds for $\THR$ and literal $\MAJ$).
(In prose, leaving the entire first half $[0,N/2)$ free, fixing the data table to $z[a]=\PAR_r(a)$ of weight $B/2$, and zeroing $[N/2+B,N)$ similarly embeds $P_{N/2,3B/2}$ at $C\equiv 0$, removing the $1/r$ factor at a slightly smaller radius; our headline bounds below use the single-entry projection of Part~(a).)

\emph{Part~(b).}
Fix a concrete deterministic depth-$d$, $W(N,k,d)$-wire $\MAJ^d$ injective sketch family $f:X_k(N)\hookrightarrow\{0,1\}^M$ with fixed good advice ($M,|\mathrm{seed}(f)|=\poly(B,m)$, $2^{O(Bm)}$-time evaluable on $X_k(N)$ given that advice).
Include its verifier tags (\id{3\_gen} and $L_{\mathrm{par}}$, with program selector and adequate polynomial padding $q_3,q=\poly(B,m)\ge Bm$) in the fixed clocked language $L_{\mathrm{kern}}^{(f)}\in\classE$ \emph{before} assuming $L_{\mathrm{kern}}^{(f)}\in\TC_{D_0}[n^j]$:
\begin{itemize}
  \item \emph{Compiling $Y_{r,m^5}$ without Hall tables:} Run the balanced prefix of Proposition~\ref{prop:balanced-prefix} (depth $4D_0+3$, or $4D_0+13$ unfused), evaluate $f(z_2)$ in depth $d$ in parallel with $\mathrm{ok\_wt}$ ($2N-1$ pins), and invoke a single Hall-free decision bit in Tag~3 on $(\id{tag}=\id{3\_gen},\allowbreak m,\allowbreak C_2,\allowbreak \id{seed}(f),\allowbreak f(z_2),\allowbreak \mathrm{valid}_1,\allowbreak \mathrm{valid}_2,\allowbreak \mathrm{ok\_wt})$ of padded length $q_3=\poly(B,m)\ge Bm$.
  Tag~3 checks whether there exists $y=\ttab(C)\oplus\ind_P\in Y_{r,m^5}$ ($C\in\mathcal{C}_{m^5}$ within $104B$ of $C_2$, $|P|\le 2B$) with $\wt(y\oplus\ttab(C_2))\le k$ and $f(y\oplus\ttab(C_2))=f(z_2)$ (time $2^{O(Bm)}\le 2^{O(q_3)}$).
  Whenever $\mathrm{ok\_wt}=1$, injectivity of $f$ on $X_k(N)$ forces $x\oplus\ttab(C_2)=y\oplus\ttab(C_2)$ and hence $x=y\in Y_{r,m^5}$.
  Total depth is $(4D_0+3)+d+D_0=5D_0+d+3$ ($5D_0+d+14$ unfused with separate 4-flag AND) and wires are $W(N,k,d)+O(Nm^{6j})$.
  \item \emph{Compiling $P_{N,k}$.} Define the tag $L_{\mathrm{par}}$ inside $L_{\mathrm{kern}}^{(f)}$ on padded inputs $w=(m,\mathrm{seed}(f),y)$ of length $q=\poly(B,m)\ge Bm$ by $w\in L_{\mathrm{par}}\iff\exists z\in X_k(N):f(z)=y\land\PAR_N(z)=1$.
  Enumerating all $|X_k(N)|\le(k+1)N^k=2^{O(Bm)}$ vectors evaluates $f(z)$ in $2^{O(Bm)}\le 2^{O(q)}$ time, so $L_{\mathrm{kern}}^{(f)}\in\classE$.
  Composing the depth-$D_0$, $O(q^j)=N^{o(1)}$-wire circuit for $L_{\mathrm{par}}$ on top of $f$ computes $P_{N,k}$ in depth $D_0+d$ and $W(N,k,d)+N^{o(1)}$ wires.
  In particular, if a fixed sketch family achieves $W(N,k,d)=O(N\poly(m))$ (zero-$B$) at fixed depth $d$, then under $\classE\subseteq\TC$ the fixed language $L_{\mathrm{kern}}^{(f)}\in\classE$ admits some constants $(D_0,j)$, so any all-depth lower bound $W_{\MAJ^t}(P_{N,k})\ge Nm^{\omega(1)}$ refutes every candidate $(D_0,j)$ and implies $\classE\not\subseteq\TC$.
\end{itemize}
\end{proof}

\subsection{Depth-One Sketch Lower Bounds}
\label{sec:depth1-walls}

We recall the classical Sperner--Littlewood--Offord antichain estimate~\citep{Sperner28,Erdos45}: for any integer $t\ge 0$, $b_t:=2^{-t}\binom{t}{\lfloor t/2\rfloor}\le (t+1)^{-1/2}$ (immediate by induction from $b_0=1$ and $b_{2h+1}=b_{2h+2}=b_{2h}\frac{2h+1}{2h+2}$ using $(2h+1)(2h+3)\le(2h+2)^2$).

\begin{proof}[Proof of Theorem~\ref{thm:depth123-lbs}(a)]
Let $H_1=(h_1,\dots,h_{G_1}):\{0,1\}^N\to\{0,1\}^{G_1}$ have nonzero wire count $W_1=\sum_{u=1}^{G_1} f_u$ and separate $z$ from $z+e_i$ for all $z\in X_{k-1}(N)$ and $i\notin\supp(z)$.
Every coordinate $i\in[N]$ has degree $\deg(i)\ge 1$ since $H_1(0)\ne H_1(e_i)$.

\emph{Depth-$1$ $\ORgate$ ($k\ge 1$).}
Write $H_1(z)=A\cdot_{\mathrm{OR}} z$ for $A\in\{0,1\}^{G_1\times N}$.
If column $j$ were covered by the union of at most $k-1$ other columns $S$, then $\ind_S\ne\ind_{S\cup\{j\}}\in X_k(N)$ would share the same $\ORgate$-sketch; thus $A$ is $(k-1)$-disjunct.
Call a column \emph{private} if it is the unique $1$ in some row; at most $p\le G_1$ columns are private (each of weight $\ge 1$).
Every non-private column $j$ shares each of its rows with at least one competitor column; picking one competitor per row yields a covering set of size $\le\wt(A_{\cdot,j})$, so $(k-1)$-disjunctness forces $\wt(A_{\cdot,j})\ge k$.
Hence $W_1=\nnz(A)\ge p+k(N-p)\ge kN-(k-1)G_1$.
Separately, assume an $\ORgate$ layer $H_1(x)=A\cdot_{\mathrm{OR}} x$ is injective on $Y_{r,m^5}$ itself ($m\ge 4096$), and restrict $A$ to the $N-B$ nondata columns: if nondata column $j$ were covered by $T$ of at most $2B-3$ other nondata columns, setting to $1$ both data locations addressed by $T$ and $T\cup\{j\}$ yields two distinct members of $Y_{r,m^5}$ near $C\equiv 0$ (each of weight $\le 2B$) with identical images; thus the restricted matrix is $(2B-3)$-disjunct and $W_1\ge (2B-2)(N-B)-(2B-3)G_1$.

\emph{Unit-weight signed $\MAJ^1$ with aggregate coefficients in $\{-1,0,1\}$ ($k\ge 2$).}
Call a gate $h_u$ \emph{small} if $f_u\le 2k-1$; at most $(2k-1)G_1$ coordinates touch any small gate.
Fix any remaining coordinate $i^*$ (touching only gates with $f_u\ge 2k$) and suppose for contradiction that $d:=\deg(i^*)\le d_0:=\lfloor\sqrt{k-1}\rfloor$.
In each incident gate $u\in G(i^*)$, $|\supp(h_u)\setminus\{i^*\}|\ge 2k-1$, so by pigeonhole one sign class $\sigma_u\in\{-1,+1\}$ contains at least $k$ coordinates.
Since $d^2\le k-1$, greedily choosing pairwise disjoint subsets $T_1,\dots,T_d\subseteq[N]\setminus\{i^*\}$ of size $d$ from the majority sign classes of $u_1,\dots,u_d$ uses at most $(a-1)d\le d^2-d\le k-1-d$ coordinates before step $a$, leaving at least $k-(k-1-d)=d+1>d$ unused coordinates of sign $\sigma_{u_a}$ in $\supp(h_{u_a})\setminus\{i^*\}$.
Draw $r_1,\dots,r_d\in\{0,\dots,d\}$ independently and uniformly, and define $z\in\{0,1\}^N$ by setting the first $r_a$ coordinates of $T_a$ to $1$ and all other coordinates to $0$.
Then $\wt(z)\le d^2\le k-1$, so $z,z+e_{i^*}\in X_k(N)$.
Conditioned on $(r_b)_{b\ne a}$, the linear form of $h_{u_a}(z)$ equals $c_0+\sigma_{u_a}r_a$, taking $d+1$ distinct integer values, at most \emph{one} of which is the boundary where adding the aggregate coefficient $w_{u_a,i^*}\in\{\pm 1\}$ changes $h_{u_a}$.
By a union bound, $\Prb[\exists u\in G(i^*):h_u(z)\ne h_u(z+e_{i^*})]\le\frac{d}{d+1}<1$, yielding a collision $H_1(z)=H_1(z+e_{i^*})$, contradiction.
Therefore every remaining coordinate has $\deg(i^*)\ge\lfloor\sqrt{k-1}\rfloor+1\ge\sqrt k$ (exact for every integer $k\ge 2$), proving $W_1\ge(N-(2k-1)G_1)\sqrt k$.

\emph{Real-weight $\THR^1$ gates ($k\ge 5$, $G_1\ge 1$).}
For each gate $u\in[G_1]$, order $\supp(h_u)$ by nonincreasing $|w_{u,j}|$ (fixing any tie order), defining $\rank_u(j)\in\{1,\dots,f_u\}$.
Set $d_0:=\lfloor((k-1)/4)^{1/3}\rfloor\ge 1$ and $L:=\{i\in[N]:\deg(i)\le d_0\}$.
Fix any $i^*\in L$ with $d=\deg(i^*)\in[1,d_0]$, and put $s_*(d):=4d^2$, noting $d\cdot s_*(d)=4d^3\le 4d_0^3\le k-1$.
For each $u\in G(i^*)$, let $P_u(i^*)=\{j\in\supp(h_u)\setminus\{i^*\}:|w_{u,j}|\ge |w_{u,i^*}|\}$ ($|P_u(i^*)|\ge\rank_u(i^*)-1$), pick $T_u\subseteq P_u(i^*)$ of size $t_u:=\min(|P_u(i^*)|,4d^2)$, and set $T:=\bigcup_{u\in G(i^*)} T_u\subseteq[N]\setminus\{i^*\}$.
Since $|T|\le k-1$, every $z\in\{0,1\}^T$ (zero outside $T$) has $z,z+e_{i^*}\in X_k(N)$, so separation forces $\{0,1\}^T\subseteq\bigcup_{u\in G(i^*)} B_u$, where $B_u=\{z:h_u(z)\ne h_u(z+e_{i^*})\}$.

Draw $z\sim\{0,1\}^T$ uniformly.
For a fixed $u\in G(i^*)$, condition on any assignment to $z_{T\setminus T_u}$ (no disjointness between $T_u$ and $T_{u'}$ is needed).
Let $a=w_{u,i^*}$ and let $\theta'$ be the translated threshold; flipping $i^*$ changes $h_u$ iff $\sum_{j\in T_u} w_{u,j}z_j$ lands in a half-open interval of length $|a|$ ($[\theta'-a,\theta')$ if $a>0$, $[\theta',\theta'-a)$ if $a<0$).
Complementing negatively weighted coordinates in $T_u$, every coordinate has weight $\ge |a|$, so any strict comparability increases the sum by $\ge |a|$, making each slice of $B_u$ an exact antichain in $\{0,1\}^{T_u}$.
By Sperner's theorem, $\Prb[B_u]\le b_{t_u}\le(t_u+1)^{-1/2}$.
When $t_u<4d^2$, $t_u+1\ge\rank_u(i^*)$ and $\rank_u(i^*)\le 4d^2\le 4d_0^2$; when $t_u=4d^2$, $(t_u+1)^{-1/2}=(4d^2+1)^{-1/2}$.
A union bound over $u\in G(i^*)$ gives
\[
  1 \;\le\; \sum_{u\in G(i^*)} \frac{1}{\sqrt{t_u+1}}
  \;\le\; \frac{d}{\sqrt{4d^2+1}} + \sum_{\substack{u\in G(i^*)\\ \rank_u(i^*)\le 4d_0^2}}\frac{1}{\sqrt{\rank_u(i^*)}}.
\]
Since $d/\sqrt{4d^2+1}<1/2$, the second sum strictly exceeds $1/2$.
Summing over all $i^*\in L$ and applying $\sum_{r=1}^m r^{-1/2}\le 2\sqrt m$ together with Cauchy--Schwarz:
\[
  \frac{1}{2}|L| \;<\; \sum_{u=1}^{G_1}\sum_{r=1}^{\min(f_u,4d_0^2)}\frac{1}{\sqrt r}
  \;\le\; 2\sum_{u=1}^{G_1}\sqrt{\min(f_u,4d_0^2)}
  \;\le\; \min\!\big(4 d_0 G_1,\; 2\sqrt{G_1 W_1}\big).
\]
Now suppose $W_1<\frac{1}{2}N((k-1)/4)^{1/3}<\frac{1}{2}N(d_0+1)$.
Then fewer than $N/2$ coordinates can have degree $\ge d_0+1$, forcing $|L|>N/2$.
Substituting the strict bound $|L|>N/2$ into $\frac{1}{2}|L|<2\sqrt{G_1 W_1}$ yields $\frac{N}{4}<2\sqrt{G_1 W_1}\implies W_1>\frac{N^2}{64 G_1}$, proving~\eqref{eq:thr1-hyperbolic} with strict slack---hence strictly forcing $G_1>N/(64D)$ whenever $W_1=DN$ with $D<\frac{1}{2}((k-1)/4)^{1/3}$ (and simultaneously $G_1>\frac{N}{16 d_0}$).
\end{proof}

\subsection{Unconditional Depth-2 and Depth-3 Real \texorpdfstring{$\THR$}{THR} Wire Lower Bounds}
\label{sec:depth23-lbs}

We prove a random-restriction lemma for a single gate.
Its depth-two consequence is weaker than the edge-slicing bound in
Section~\ref{sec:related}, but gives a self-contained route to
Theorem~\ref{thm:depth123-lbs}(c).

\begin{lemma}[Self-contained $\THR^1$ random-restriction non-constancy and non-linearity bounds]
\label{lem:thr1-nc}
Let $h(x)=\ind[\sum_{i=1}^f w_i x_i\ge\theta]$ be any real-weight $\THR^1$ gate of fan-in $f\ge 1$ ($w_i\ne 0$).
Let $\rho\in\{0,1,*\}^f$ independently keep each coordinate live ($*$) with probability $p\in(0,1/2]$ and fix it to uniform $\{0,1\}$ with probability $1-p$.
Then
\begin{align}
  \Prb_\rho\big[h|_\rho\text{ is non-constant}\big] &\;\le\; 2\sqrt 2\,p\sqrt f,
  \label{eq:thr1-nc} \\
  \Prb_\rho\big[h|_\rho\text{ is neither constant nor a single literal}\big] &\;\le\; 4\sqrt 2\,p^{3/2} f.
  \label{eq:thr1-nl}
\end{align}
\end{lemma}
\begin{proof}
By sign symmetry of uniform $\{0,1\}$ assignments, orient coordinates so $w_1\ge w_2\ge\dots\ge w_f>0$.
Let $S=\{i\in[f]:\rho_i=*\}$ and $L=\sum_{j\notin S} w_j\rho_j$.
Then $h|_\rho$ is non-constant iff $L\in[\theta-\sum_{i\in S} w_i,\,\theta)$.
Partition this half-open interval into $|S|$ contiguous half-open subintervals $I_i=[a_i,a_i+w_i)$ ($i\in S$).
Conditioned on $S$ and on all fixed coordinates in $\{i+1,\dots,f\}\setminus S$, there remain $M_i:=|\{1,\dots,i-1\}\setminus S|$ independent uniform fixed coordinates of weight $\ge w_i$, so the assignments landing $L\in I_i$ form an exact antichain in $\{0,1\}^{M_i}$.
By Sperner's theorem, $\Prb[L\in I_i\mid S]\le (M_i+1)^{-1/2}$.
Averaging over $S$: the indicator $\ind[i\in S]$ is independent of $M_i\sim\mathrm{Bin}(i-1,1-p)$, and the exact binomial identity $\E[(M_i+1)^{-1}]=\frac{1-p^i}{i(1-p)}\le\frac{2}{i}$ (for $1-p\ge 1/2$) combined with Jensen's inequality gives
\[
  \Prb_\rho\big[h|_\rho\text{ non-constant}\big]
  \;\le\; \sum_{i=1}^f p\,\E\!\left[\frac{1}{\sqrt{M_i+1}}\right]
  \;\le\; \sum_{i=1}^f p\sqrt{\frac{2}{i}}
  \;\le\; 2\sqrt 2\,p\sqrt f,
\]
proving~\eqref{eq:thr1-nc}.
For~\eqref{eq:thr1-nl}: if $f\le 1$, every restriction is constant or a single literal (probability $0$).
If $pf>1$, then $\sqrt f<\sqrt p\,f$, so~\eqref{eq:thr1-nc} immediately yields $\le 2\sqrt 2\,p\sqrt f\le 4\sqrt 2\,p^{3/2} f$.
If $f\ge 2$ and $pf\le 1$, then $h|_\rho$ is nonlinear only if $h|_\rho$ is non-constant \emph{and} $|S|\ge 2$, meaning there exist $i\in S$ with $L\in I_i$ and some $b\in S\setminus\{i\}$.
Conditioned on $i,b\in S$, the count $M_i=|(\{1,\dots,i-1\}\setminus\{b\})\setminus S|$ follows $\mathrm{Bin}(r_{i,b},1-p)$ with $r_{i,b}+1\ge\max(1,i-1)$ independently of $\{i,b\in S\}$.
By the same binomial-Jensen bound,
\begin{align*}
  \Prb_\rho\big[h|_\rho\text{ nonlinear}\big]
  &\;\le\; \sum_{i=1}^f\sum_{b\ne i} p^2\sqrt{\frac{2}{\max(1,i-1)}}
   \;\le\; \sqrt 2\,p^2(f-1)\big(1+2\sqrt{f-1}\big) \\
  &\;\le\; 4\sqrt 2\,p^2 f^{3/2}
   \;\le\; 4\sqrt 2\,p^{3/2} f,
\end{align*}
using $1+2\sqrt{f-1}\le 4\sqrt f$ and $\sqrt{pf}\le 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:depth123-lbs}(b)--(c)]
\emph{Part~(b): Self-contained depth-$2$ real $\THR^2$ on $\PAR_n$, $P_{N,k}$, and $Y_{r,m^5}$.}
Consider any $\THR^2$ circuit (arbitrary real weights and skip wires) computing $\PAR_n$ (or $\neg\PAR_n$) for $n\ge 1$ with $W_1$ Layer-$1$ wires.
Set $W:=\max(W_1,n)\ge 1$, and suppose for contradiction that $W < n^{3/2}/91$.
Put $p:=(8\sqrt 2\,W)^{-2/3}$; since $8\sqrt 2\,W\ge 8$, we have $p\in(0,1/4]\subseteq(0,1/2]$ and $4\sqrt 2\,p^{3/2} W_1\le 4\sqrt 2\,p^{3/2} W = \frac{1}{2}$.
Moreover,
\[
  (pn)^3 \;=\; \frac{n^3}{(8\sqrt 2\,W)^2} \;=\; \frac{n^3}{128 W^2} \;>\; \frac{91^2 W^2}{128 W^2} \;=\; \frac{8281}{128} \;>\; 64 \;=\; 4^3,
\]
so $pn>4$.
Draw $\rho\in\{0,1,*\}^n$ as in Lemma~\ref{lem:thr1-nc}, setting $S=\rho^{-1}(*)$.
By Chebyshev on $|S|\sim\mathrm{Bin}(n,p)$ (variance $np(1-p)<np$), $\Prb[|S|\le 1]\le\frac{pn}{(pn-1)^2}<\frac{4}{9}<\frac{1}{2}$.
By~\eqref{eq:thr1-nl} summed over all Layer-$1$ gates, $\Prb[\exists v : h_v|_\rho\text{ nonlinear}]\le 4\sqrt 2\,p^{3/2} W_1\le\frac{1}{2}$.
Since $\frac{4}{9}+\frac{1}{2}<1$, some restriction $\rho$ leaves $|S|\ge 2$ live variables on which every Layer-$1$ gate is constant or a single literal, folding into the single top $\THR^1$ gate computing $\PAR_{|S|}$ (or $\neg\PAR_{|S|}$)---impossible because $\PAR_2$ is not linearly separable.
Hence $\max(W_1,n)\ge n^{3/2}/91$.
For $n\ge 2$, flipping any single coordinate $x_i$ flips $\PAR_n$, so every coordinate must appear with nonzero weight in at least one Layer-$1$ gate or on a direct skip wire to the top gate; thus $W_1+W_2^{\mathrm{skip}}\ge n$, giving total wire count $W_{\THR^2}(\PAR_n)=W_1+W_2\ge\max(W_1,n)\ge n^{3/2}/91$.

For $P_{N,k}$ with $2\le k\le N$ (replacing $k$ by $\min(k,N)$ if $k>N$; for $k=1$, testing $0^N$ against each singleton $e_i$ forces every input to be read, so $W\ge N$), choose $q=\lfloor N/k\rfloor$ disjoint $k$-blocks of $[N]$ $B_1,\dots,B_q$.
Zeroing $[N]\setminus B_a$ yields a $\THR^2$ circuit $C_a$ computing $\PAR_k$ on $\{0,1\}^{B_a}\subseteq X_k(N)$ (pruning any constant or dead Layer-$1$ gates ensures $G_1(C_a)\le W_1(C_a)$).
Across $a=1,\dots,q$, the Layer-$1$ wires $W_1(C_a)$ and direct input-skip wires $W_2^{\mathrm{skip}}(C_a)$ are pairwise disjoint and each satisfies $W_1(C_a)+W_2^{\mathrm{skip}}(C_a)\ge\max(W_1(C_a),k)\ge k^{3/2}/91$.
Summing over $a=1,\dots,q$ yields $W_{\THR^2}(P_{N,k})\ge\lfloor N/k\rfloor k^{3/2}/91=\Omega(N k^{1/2})$.
Applying Theorem~\ref{thm:proj-winwin}(a) at $n_0=\lfloor N/(2r)\rfloor$ and $k_0=2B-1$ gives $W_{\THR^2}(Y_{r,m^5})=\Omega((N/r)B^{1/2})$ for $m\ge 4096$.

\emph{Part~(c). Reduction from sparse parity at depth three to dense parity at depth two.}
Let $C$ be any real-weight $\THR^3$ circuit (arbitrary skip wires) computing $P_{N,k}$ with total wires $W=W_1+W_2+W_3$, where $k\ge 1$ and $N\ge 2^{18}k^{5/3}$.
First, testing $0^N$ against every singleton $e_i\in X_k(N)$ shows every input coordinate must appear with nonzero weight in $C$, so $W\ge N$.
Put $D:=\max(W/N,1)=W/N\ge 1$, and suppose for contradiction that $W<\frac{1}{50} N k^{1/23}$, so $D\le\frac{1}{50}k^{1/23}$.
Since $D\ge 1$, this forces $k^{1/23}\ge 50$, i.e., $k\ge 50^{23}>10^5$.
Take explicit integer ceilings:
\begin{align*}
  s_1 &:= \lceil 256 D^2\rceil \le 257 D^2, &
  F &:= \lceil 16 D s_1\rceil \le 4128 D^3, \\
  R &:= \lceil 16 D F\rceil \le 66049 D^4, &
  k' &:= \left\lfloor\sqrt{\frac{k-1}{1286 D^3}}\right\rfloor.
\end{align*}
(Since $D\le k^{1/23}/50$ and $k\ge 50^{23}$, $(k-1)/(1286 D^3)\ge 100$, so $k'\ge 10$ and $k'\ge\frac{9}{10}\sqrt{(k-1)/(1286 D^3)}\ge\frac{9}{400}\sqrt k/D^{3/2}$.)
Partition Layer-$1$ gates $L_1$ into three disjoint classes by input fan-in $f_v$ and total outgoing fan-out $d_{\mathrm{out}}(v)$ into Layers~$2$ and~$3$ ($\sum_{v\in L_1} f_v=W_1\le DN$, $\sum_{v\in L_1} d_{\mathrm{out}}(v)\le W_2+W_3\le DN$):
\[
  \mathrm{I}=\{v : f_v\le F \land d_{\mathrm{out}}(v)\le R\}, \qquad
  \mathrm{II}=\{v : f_v>F\}, \qquad
  \mathrm{III}=\{v : f_v\le F \land d_{\mathrm{out}}(v)>R\},
\]
noting $|\mathrm{II}|\le DN/F$ and $|\mathrm{III}|\le DN/R$.

Draw a uniformly random $k'$-subset $B\subseteq[N]$, and write $B_v:=B\cap\supp(h_v)$ and $X_v:=|B_v|$.
\begin{enumerate}
  \item \emph{Hypergeometric moments:} $\E_B[\sum_{v\in L_1} X_v]=\frac{k'}{N}W_1\le Dk'$, and because $\frac{f_v-1}{N-1}\le 1$,
  \[
    \E_B\!\left[\sum_{v\in L_1} X_v^2\right]
    \;=\; \sum_{v\in L_1}\left(\frac{k' f_v}{N} + \frac{k'(k'-1)f_v(f_v-1)}{N(N-1)}\right)
    \;\le\; \frac{(k')^2}{N} W_1 \;\le\; D(k')^2.
  \]
  \item \emph{Type-I collisions and Type-III hits:} Using $x\ind[x\ge 2]\le x(x-1)$ and $\frac{f_v-1}{N-1}\le\frac{F}{N}$ on $\mathrm{I}$, $\E_B[\sum_{v\in\mathrm{I}} X_v\ind[X_v\ge 2]]\le\frac{DF(k')^2}{N}$.
  For $\mathrm{III}$, $\E_B[\sum_{v\in\mathrm{III}} X_v]\le\frac{k'F}{N}|\mathrm{III}|\le\frac{DFk'}{R}\le\frac{k'}{16}$ (since $R\ge 16DF$).
  \item \emph{Type-II rank filtering.} Order $\supp(h_v)$ by nonincreasing $|w_{v,j}|$, defining $\rank_v(j)\in[f_v]$ and $r_v:=\min_{i\in B_v}\rank_v(i)$ when $X_v\ge 1$.
  Call $v\in\mathrm{II}$ \emph{rank-good} if $X_v\ge 1$ and $r_v>s_1 X_v^2$ (else \emph{rank-bad}).
  \begin{itemize}
    \item For $X_v=1$: $\E_B[\sum_{v\in\mathrm{II}}\ind[X_v=1\land r_v\le s_1]]\le\frac{k's_1}{N}|\mathrm{II}|\le\frac{Ds_1 k'}{F}\le\frac{k'}{16}$ (since $F\ge 16Ds_1$).
    \item For $X_v\ge 2$: let $A_v$ be the top $\min(f_v,s_1(k')^2)$ variables of $h_v$.
    Whenever $X_v\ge 2$ and $r_v\le s_1 X_v^2\le s_1(k')^2$, we have $|B_v\cap A_v|\ge 1$, giving at least $X_v-1\ge X_v/2$ ordered distinct pairs $(a,b)\in(B_v\cap A_v)\times B_v$.
    Hence $X_v\ind[X_v\ge 2\land r_v\le s_1 X_v^2]\le 2\sum_{a\in A_v}\sum_{b\in\supp(h_v)\setminus\{a\}}\ind[a,b\in B]$. Summing over $v\in\mathrm{II}$ and taking expectations gives an upper bound of $2\sum_{v\in\mathrm{II}} s_1(k')^2 f_v\frac{(k')^2}{N(N-1)}\le\frac{2Ds_1(k')^4}{N-1}$.
  \end{itemize}
  \item \emph{Sperner blinding of rank-good Type-II gates:} For each $v\in\mathrm{II}^{\mathrm{good}}$, because $r_v>s_1 X_v^2$ and $s_1$ is an integer, the top $t_v:=s_1 X_v^2$ variables $T_v$ of $h_v$ are \emph{automatically disjoint from $B$} and satisfy $|w_{v,j}|\ge w^*_v:=\max_{i\in B_v}|w_{v,i}|$.
  Set $T:=\bigcup_{v\in\mathrm{II}^{\mathrm{good}}} T_v\subseteq[N]\setminus B$ (so $|T|\le s_1\sum_{v\in L_1} X_v^2$) and draw $z_T\sim\{0,1\}^T$ uniformly (zeroing $[N]\setminus(B\cup T)$).
  Conditioned on any fixed $z_{T\setminus T_v}$, as $z_B$ varies over $\{0,1\}^{B_v}$, $\sum_{i\in B_v} w_{v,i}z_i$ spans an interval of length $\le X_v w^*_v$.
  Complement the bits in $T_v$ with negative coefficients and translate
  the threshold accordingly. This preserves their uniform law and makes
  each coefficient at least $w^*_v$.
  Partitioning the resulting half-open non-constancy interval for $\sum_{j\in T_v} w_{v,j}z_j$ into $X_v$ subintervals of length $\le w^*_v$ gives $X_v$ strict antichains in $\{0,1\}^{T_v}$, so Sperner's theorem yields
  \[
    \Prb_{z_T}\big[h_v(z_T+\cdot)\text{ non-constant on }\{0,1\}^B\big]
    \;\le\; \frac{X_v}{\sqrt{t_v+1}} \;<\; \frac{1}{\sqrt{s_1}} \;\le\; \frac{1}{16D}.
  \]
  Multiplying by $X_v$ and taking expectation over $(B,z_T)$ gives
  \[
    \E\!\left[\sum_{v\in\mathrm{II}^{\mathrm{good}}} X_v\,\ind[h_v\text{ non-constant}]\right]
    \;\le\; \frac{Dk'}{16D} \;=\; \frac{k'}{16}.
  \]
  \item \emph{Simultaneous realization and collapse:} Put $U_1:=\sum_{v\in L_1} X_v^2$ ($\E[U_1]\le D(k')^2$), let $U_2$ be $\sum_{v\in\mathrm{I}:X_v\ge 1} d_{\mathrm{out}}(v)$ plus the number of direct skip wires from $B$ to Layers~$2$ and~$3$ ($\E[U_2]\le(R+1)Dk'$), and let $U_3$ be the sum of all five bad-gate $X_v$ counts above.
  To bound the two remaining error terms, use $k'\le\sqrt k$,
  $D\le k^{1/23}/50$ and $D^3(k')^2\le k/1286$. Then
  \[
    \frac{DFk'}{N}\le\frac{4128\,k^{4/23+1/2}}{2^{18} k^{5/3}}<\frac1{32},
    \qquad
    \frac{2Ds_1(k')^3}{N-1}
      \le\frac{514\,k^{3/2}}{1286(N-1)}<\frac1{32}.
  \]
  Together with the other three bounds of $k'/16$ each, this gives
  $\E[U_3]\le k'/4$.
  Therefore
  \[
    \E\!\left[\frac{U_1}{5D(k')^2} + \frac{U_2}{5(R+1)Dk'} + \frac{U_3}{k'/2}\right]
    \;\le\; \frac{1}{5}+\frac{1}{5}+\frac{1}{2} \;=\; \frac{9}{10} \;<\; 1.
  \]
  Fix a realization $(B,z_T)$ with bracketed sum $<1$.
  Then $|T|\le s_1 U_1<5Ds_1(k')^2\le 1285 D^3(k')^2$, so $|T|+|B|\le 1286 D^3(k')^2\le k-1<k$, guaranteeing $z_T+z_{B'}\in X_k(N)$ for every $z_{B'}\in\{0,1\}^{B'}$.
  Fixing to zero every variable in $B$ touched by any bad gate leaves $B'\subseteq B$ of size $n'=|B'|>k'/2$, hence $n'\ge\lceil k'/2\rceil$ (so $k'\le 2n'$), on which every Type-II and Type-III gate is constant and every Type-I gate touches at most one variable of $B'$ (collapsing to a literal or constant).
  Folding Layer~$1$ into Layers~$2$--$3$ produces a $\THR^2$ circuit $C'$ computing $\PAR_{n'}$ (up to $\PAR(z_T)$) with
  \[
    W_1(C') \;\le\; U_2 \;<\; 5(R+1)Dk' \;\le\; 5(66050 D^4)D(2n') \;\le\; 660510 D^5 n'.
  \]
\end{enumerate}

Applying the dense-parity inequality from part~(b) gives
$(n')^{3/2}/91\le\max(W_1(C'),n')\le 660510 D^5 n'$, hence $\sqrt{n'}\le 660510\cdot 91 D^5$.
Since $n'\ge k'/2\ge\frac{9}{800}\sqrt k/D^{3/2}\ge\sqrt k/(120 D^{3/2})$, we obtain
\begin{align*}
  \sqrt k &\;\le\; 120 D^{3/2} n' \;\le\; 120 D^{3/2}(660510\cdot 91 D^5)^2, \\
  k &\;\le\; 120^2(660510\cdot 91)^4 D^{23} \;\le\; (660510\cdot 91\cdot 12)^4 D^{23}.
\end{align*}
Since $(660510\cdot 91\cdot 12)^4 < 50^{23}$, we obtain $k < 50^{23} D^{23}$,
contrary to $D\le k^{1/23}/50$. This proves~\eqref{eq:thr3-lb}.
For the projection in Theorem~\ref{thm:proj-winwin}(a), take
$n_0=\lfloor N/(2r)\rfloor$ and $k_0=2B-1$.
Indeed $n_0\ge 2^m/(4r)$ and $k_0<2^{r+1}$, so
$m\ge r^2$ and $r\ge 64$ give $n_0\ge 2^{18}k_0^{5/3}$.
Thus the bound on $Y_{r,m^5}$ holds even under the promise $\wt(x)\le 2B$.
\end{proof}

\subsection{A finite wire bound for ordinary parity}
\label{sec:parity-upper}

For comparison, we give an explicit pin count for the Fibonacci construction
for ordinary parity~\citep{PS94}. This construction has no weight promise.

\begin{proposition}[Fibonacci parity circuit]
\label{prop:parity-upper}
For every $t\ge 2$ and $N\ge 2$, let $F=\lceil N^{1/(F_{t+1}-1)}\rceil$.
There is a strictly layered literal unit-weight $\MAJ$ circuit of depth $t$
computing $\PAR_N$ with at most
\[
  2(t-1)NF+2\max(1,t-2)F^{F_{t-1}}+2
\]
pins. For each fixed $t$ this is $O_t(N^{1+1/(F_{t+1}-1)})$.
\end{proposition}
\begin{proof}
Fix any depth $t\ge 2$ and input length $N\ge 2$, and set $F:=\lceil N^{\frac{1}{F_{t+1}-1}}\rceil\ge 2$.
Define block branching factors $L_a:=F^{F_a}$ for $a=1,\dots,t-1$.
By the Fibonacci sum identity $\sum_{a=1}^{t-1} F_a=F_{t+1}-1$, we have $L_1 L_2\cdots L_{t-1}=F^{F_{t+1}-1}\ge N$.
Set $n_0:=N$, $n_1:=N$, and $n_{a+1}:=\lceil n_a/L_a\rceil=\lceil N/(L_1\cdots L_a)\rceil$ for $1\le a\le t-1$ (so $n_t=1$).

View each raw input bit $x_i$ as a size-$1$ block $[x_i]$.
Inductively at Layer~$a\in\{1,\dots,t-1\}$, we have $n_a$ blocks from Layer~$a-1$ containing $n_{a-1}$ physical bits whose blockwise alternating sums $p^{(a-1)}_u\in\{0,1\}$ satisfy $\bigoplus_{u=1}^{n_a} p^{(a-1)}_u=\PAR_N(x)$.
Group $[n_a]$ into $n_{a+1}$ superblocks $B^{(a)}_1,\dots,B^{(a)}_{n_{a+1}}$ of sizes $g_b\le L_a$ ($\sum_b g_b=n_a$).
For each superblock $b$ (total incoming wires $m_b=\sum_{u\in B^{(a)}_b} b_u$) and each $j\in\{1,\dots,g_b\}$, Layer~$a$ computes $h^{(a)}_{b,j}=\ind[\sum_{u\in B^{(a)}_b} p^{(a-1)}_u\ge j]$ using one literal odd-majority gate of $2m_b-1<2m_b$ pins (valid because $n_{\mathrm{pos}}(b)\ge g_b$ as in Section~\ref{sec:fibonacci-compiler}).
Then $\sum_{j=1}^{g_b}(-1)^{j+1} h^{(a)}_{b,j}=(\sum_{u\in B^{(a)}_b} p^{(a-1)}_u)\bmod 2$, preserving exact parity.
\begin{itemize}
  \item For $1\le a\le\min(2,t-1)$, $n_{a-1}=N$ and $L_a=F$, so each such layer uses at most $2NF$ pins.
  \item \emph{Layers $3\le a\le t-1$:} Since $\sum_{h=1}^{a-2} F_h=F_a-1$, $n_{a-1}=\lceil N/F^{F_a-1}\rceil<N/F^{F_a-1}+1$, so Layer~$a$ uses at most
  \[
    2 L_a n_{a-1} \;\le\; 2N\frac{F^{F_a}}{F^{F_a-1}} + 2F^{F_a} \;\le\; 2NF + 2 F^{F_{t-1}}
  \]
  pins across each of the $t-3$ layers (when $t\ge 4$).
  \item \emph{Layer~$t$ (top gate):} Since $n_t=1$ and $N\le F^{F_{t+1}-1}=F^{F_t+F_{t-1}-1}$, the single top block has $n_{t-1}=\lceil N/F^{F_t-1}\rceil\le F^{F_{t-1}}+1$ bits.
  One odd-majority gate computes $\ind[\sum_{j=1}^{n_{t-1}}(-1)^{j+1} h^{(t-1)}_{1,j}\ge 1]=\PAR_N(x)$ in $2n_{t-1}-1\le 2F^{F_{t-1}}+2$ pins.
\end{itemize}
Summing the $t-1$ grouping layers and the top gate gives the claimed
pin count, including when $t=2$ or $3$. Since $F_{t-1}\le F_{t+1}-1$,
we have $F^{F_{t-1}}=O_t(N)$ as $N\to\infty$ at each fixed depth.
\end{proof}

\section{Companion Lean~4 Formalization and Open Problems}
\label{sec:lean}

\subsection{What the Lean proofs establish}
\label{sec:lean-plan}

The companion library uses Lean~4.36.0 and Mathlib~v4.36.0.
Its theorem map records the checks for 22 source files, including 20
mathematical modules, the root module and \id{AxiomCheck.lean}.
It lists 299 named axiom checks and reports a fresh kernel replay.
The dependency check across all 3,027 distinct compiled declarations
found only \id{propext}, \id{Classical.choice} and \id{Quot.sound}.
Table~\ref{tab:lean-plan} distinguishes the finite theorems from their
complexity-theoretic interpretation.

\paragraph{The simulation hypothesis.}
Both wired compilers take the same \id{ClockedKernelSimulation} with
positive constants $D_0,j,C$ fixed before $m\ge4096$ and $d\ge3$.
At each length the hypothesis supplies depth-$D_0$ circuits for five
functions on their entire typed domains. Two find candidate programs,
one evaluates a program at a coordinate, and the two final functions
check the Fibonacci and Bloom requests. Separate simulations costing
at most $Cq^j$ wires per output bit suffice for requests of padded length
$q$ (\id{ClockedKernelSimulation.ofBits}).
The fixed-length examples in the library allow a length-dependent
constant and do not establish this family hypothesis.

\paragraph{Representation and clocks.}
The Lean implementation uses $m$-bit pointers, so an unsigned program
occupies $m+(4+2m)m^5$ bits. The evaluator also receives a polarity bit.
Its padded length is $4m^6$, and the other requests use the common
padding $2^{24}Bm^8$. These choices differ from the more compact
formats in Table~\ref{tab:tags} and give the same asymptotic wire bounds.
The library proves capacity and finite search bounds. The construction
of a clocked Turing machine and the deduction of the simulation from
$\classE\subseteq\TC$ are arguments in prose.

\begin{table}[!htbp]
\centering
\caption{Scope of the Lean proofs. Here $\alpha=1/(2F_{d-2})$ and $H$ is
the explicit overhead constant depending only on $D_0,j,C$.}
\label{tab:lean-plan}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.05}
\begin{tabularx}{\textwidth}{@{}
 >{\raggedright\arraybackslash}p{0.17\textwidth}
 >{\raggedright\arraybackslash}p{0.39\textwidth}
 >{\raggedright\arraybackslash}X@{}}
\toprule
Result & Proved in Lean & Hypotheses, variants, and prose-only steps \\
\midrule
Center model \& Lemmas \ref{lem:m0-cutoff}--\ref{lem:depth4-parity}
 & Full $16$-operation center-circuit basis (one-gate $\mathsf{NAND}$, exact
   $L_0$ counting bound), cutoff $m\ge 4096$ (and failures at $4057,4095$),
   depth-$2$ parity, and dyadic depth-$4$ parity evaluation and pin bound.
 & The sharper $2^{-15000}$ estimate in Lemma~\ref{lem:m0-cutoff} remains
   outside the proved statements. \\
\addlinespace[2pt]
Props.\ \ref{prop:unfused-prefix}, \ref{prop:balanced-prefix}
and Lemma \ref{lem:readout-sub}
 & Simultaneous coarse and refinement prefix-bank existence
   (\id{exists\_coarse}, \id{exists\_refine}), recovery guarantee within
   radius $2B$ (\id{recovery}), and circuit-wide readout substitution
   (\id{substAltSum\_circuit}) with explicit pin accounting.
 & The Lean refinement bank uses a single-permutation shared-mask variant of
   the two-permutation refinement argument. The unfused construction
   and full Hall-table variant remain in prose. \\
\addlinespace[2pt]
Lemma \ref{lem:ldpc-H3}
 & Masked LDPC matrix existence (\id{exists\_good\_ldpc\_H3}, failure
   $<2e^{-17m}$), duplicate-free row lists of length $\le N/(512B)$,
   minimum distance $>204B$, mask-seed witness, and total row capacity
   $\le 102Nm$.
 & Matches manuscript Lemma~\ref{lem:ldpc-H3} directly for all $m\ge 4096$. \\
\addlinespace[2pt]
Thms.\ \ref{thm:base-k-compiler}--\ref{thm:fib-compiler}
 & Base-$K$ and Fibonacci row circuits, parallel Fibonacci bank, and the
   end-to-end wired Fibonacci compiler \id{wiredA1} (depth $5D_0+d+2$, exact
   decider \id{wiredA1\_eval}, explicit physical wire bound
   $\le 90000000010\,dNmB^{\alpha}+HNm^{6j}$ for all $m\ge 4096$, $d\ge 3$)
   plus finite search-clock bounds and fixed-length non-vacuity checks.
 & Conditional on the explicit fixed-constant kernel simulation hypothesis
   \id{ClockedKernelSimulation}. The full base-$K$ assembly and
   asymptotic magnification consequences remain in prose. \\
\addlinespace[2pt]
Thm.\ \ref{thm:peeling-and-blockfib}
 & The one-round singleton obstruction and polynomial independence.
 & Ordered peeling, both sketch constructions and disjunct decoding
   remain in prose. \\
\addlinespace[2pt]
Thm.\ \ref{thm:bloom-compiler}
 & End-to-end wired Bloom compiler \id{wiredA2} (shared prefix and single
   common tag circuit, depth $5D_0+4$, zero-$B$ wire bound $\le HNm^{6j}$),
   zero false positives for every seed, false-negative probability $<N^{-34}$
   over uniform remapped $2mM_3$-bit seeds (\id{wiredA2\_uniform\_bits}), and
   Yao corollary (\id{wiredA2\_yao\_bits}).
 & Conditional on the same \id{ClockedKernelSimulation}.
   The asymptotic distributional implication remains in prose. \\
\addlinespace[2pt]
Thm.\ \ref{thm:proj-winwin}
 & Exact zero-center projection on promised inputs in the full
   $16$-operation circuit model.
 & Transfer to arbitrary classes and both generic sketch compilers are prose. \\
\addlinespace[2pt]
Thm.\ \ref{thm:depth123-lbs}(a) and Lemma \ref{lem:thr1-nc}
 & $\ORgate$, signed unit-weight $\MAJ^1$, and hyperbolic real-$\THR^1$
   wire bounds under adjacent-edge separation, plus the random-restriction
   lemma.
 & The direct $\ORgate$ bound under injectivity on $Y$ is proved in prose. \\
\addlinespace[2pt]
Thm.\ \ref{thm:depth123-lbs}(b)
 & \id{thr2\_parity\_lb\_sharp} and \id{thr2\_weight\_parity\_lb},
   including $\lfloor N/k\rfloor k^{3/2}/91$ for $2\le k\le N$.
 & The depth-two transfer to $Y$ and the stronger bound from
   edge slicing in Section~\ref{sec:related} are in prose. \\
\addlinespace[2pt]
Thm.\ \ref{thm:depth123-lbs}(c)
 & \id{thr3\_weight\_parity\_lb\_1\_23} gives $Nk^{1/23}/50$ for
   $k\ge 1$, $N\ge 2^{18}k^{5/3}$. The library also proves the transfer
   to $Y$ under the zero-center promise and for total deciders.
 & The transfer assumes the size inequality at the projected
   parameters. Its specialization and asymptotic form are in prose. \\
\addlinespace[2pt]
Prop.\ \ref{prop:parity-upper}
 & Exact parity and the finite pin bound for every $t,N\ge 2$.
 & The asymptotic statement at fixed depth is in prose. \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Code availability.}
See the \href{https://github.com/Zollicoff/public-cs-math-results/tree/main/Threshold_Magnification_Compilers}{\texttt{Threshold\_Magnification\_Compilers} release directory on GitHub}
for the paper and companion materials. The Lean project, including
\id{TheoremMap.md}, is in \id{Lean4/} in the full bundle and \id{anc/}
in the arXiv source archive. The README gives the verification commands.

\subsection{What would imply \texorpdfstring{$\classE\not\subseteq\TC$}{E not contained in TC0}?}
\label{sec:open}

The simulation depth and exponent are unknown. The shallow bounds in Theorem~\ref{thm:depth123-lbs} do not reach the
depths of the compiled circuits.
Two sufficient conditions would cover all choices of $D_0,j$.

\paragraph{Worst-case lower bounds.}
Suppose that for every constant depth $t$, exact majority circuits for
$Y_{r,m^5}$ need $\Omega(NB^{c_t}/\poly(m))$ wires, with
$\limsup_{t\to\infty}\varphi^t c_t=\infty$.
For each fixed $D_0$, there is then a depth $t=5D_0+d+2$ with $d\ge3$
and $c_t>1/(2F_{d-2})$. At this fixed depth, any positive power of $B$
eventually dominates every polynomial in $m$. This contradicts
Theorem~\ref{thm:fib-compiler} for every fixed $j$.

\paragraph{Distributional lower bounds.}
Alternatively, for each constant depth $t$ and exponent $c$, seek
distributions fixed independently of the circuit on which every
$O(Nm^c)$-wire depth-$t$ majority circuit has error greater than $N^{-34}$
for arbitrarily large $m$. Taking $t=5D_0+4$ and $c=6j$ would contradict
the fixed-seed conclusion of Theorem~\ref{thm:bloom-compiler}.
The order of choices matters because that seed may depend on the
distribution. Neither sufficient condition is established here.

\section*{Disclosure of AI assistance}
The authors used AI extensively under human direction for mathematical
exploration, proof discovery, parameter selection, proof review, finite
computational checks, and manuscript preparation. Section~\ref{sec:lean}
specifies which statements Lean verifies. The authors take full
responsibility for the mathematics and the text.

\clearpage
\setlength{\bibsep}{2pt plus 0.5pt}
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}